\documentclass[10pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks,breaklinks=true]{hyperref}

\hypersetup{
  pdftitle={Underparameterized Optimal Subsample Sizes in Infinite-Ensemble M-Estimator Subagging},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\calR}{\mathcal{R}}
\newcommand{\calN}{\mathcal{N}}
\newcommand{\calC}{\mathcal{C}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sign}{\operatorname{sign}}
\newcommand{\spanop}{\operatorname{span}}
\newcommand{\argmin}{\operatorname*{arg\,min}}
\newcommand{\code}[1]{\textup{\texttt{#1}}}
\newcommand{\companionrepo}{\url{https://github.com/SamPetkov/subagging-optimal-k-lean}}
\newcommand{\hashcode}[1]{\textup{\nolinkurl{#1}}}

\title[Underparameterized Optimal Subsample Sizes in Subagging]{Underparameterized Optimal Subsample Sizes in Infinite-Ensemble M-Estimator Subagging}

\author{Samuil Petkov}
\address{Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\email{samuil.petkov@phys.ens.psl.eu}
\date{9 December 2026}

\subjclass[2020]{Primary 62J05, 62F35; Secondary 62E20, 68V20}
\keywords{Subagging, regularized M-estimation, proportional asymptotics, Huber regression, overparameterized learning, H\'ajek projection, Lean 4 formalization}

\begin{document}

\begin{abstract}
We answer negatively the question posed in the SolveAll catalogue entry \emph{Overparameterized optimal subsample size for infinite-ensemble subagging}, which is motivated by a remark in the proportional-asymptotics regularized M-estimation framework of Koriyama, Patil, Du, Tan, and Bellec (\emph{Ann.\ Statist.}~54(2):796--833, 2026). For i.i.d.\ Gaussian design $x_i \sim \calN(0, I_p / p)$, linear response $y_i = \langle x_i, \theta \rangle + z_i$ with finite second moments for signal and noise, convex differentiable loss, convex penalty, and infinite-ensemble subagging $\tilde\theta_\infty(\lambda, k) = \binom{n}{k}^{-1} \sum_{|I|=k} \hat\theta_I(\lambda)$ over uniform $k$-subsamples without replacement, the problem asks whether in the vanishing-regularization regime $\lambda = \lambda_{n,p} \to 0^+$ the optimal subsample size $k^\star_{n,p}(\lambda_{n,p}) \in \argmin_{1 \le k \le n} \calR_{n,p}(\lambda_{n,p}, k)$ always satisfies $\limsup_{n,p \to \infty} k^\star_{n,p}(\lambda_{n,p}) / \min\{n, p\} \le 1$ (and correspondingly $\limsup k^\star_{n,p}(\lambda_{n,p}) / p \le 1$ when $p < n$) across general losses and penalties.

We construct an explicit counterexample satisfying every hypothesis of the SolveAll formulation, as well as Assumptions~A--C and D(1), D(2), D(4) of Koriyama et~al.\ (their Assumption~D(3), unique solvability of their System~1a, is not verified here and is not used by our proof): proportional aspect ratio $n(p) = 6400\,p > p$ ($\gamma = p/n = 1/6400 \in (0,1)$), i.i.d.\ signal $\theta_j \sim \calN(0, 100^2)$, symmetric mean-zero three-component Gaussian mixture noise $z_i \sim \frac{3}{4}\calN(0, 10^{-2}) + \frac{1}{8}\calN(-2\times 10^5, 1) + \frac{1}{8}\calN(2\times 10^5, 1)$ (finite moments of all orders and $\supp(F_z) = \R$), Huber loss $\ell$ with threshold~$1$, ridge penalty $\mathsf{reg}(b) = b^2/2$, and vanishing positive regularization $\lambda_p = 10^{-14}/p \to 0^+$. Without invoking random matrix asymptotics or convex Gaussian min-max theorems, we prove three explicit non-asymptotic finite-sample bounds on the expected excess squared prediction risk $\calR_{n,p}(\lambda, k) = \E[\frac{1}{p}\|\tilde\theta_\infty(\lambda, k) - \theta\|_2^2]$: (1)~$\calR_{n,p}(\lambda, k) \ge 2500$ for all $p \ge 1$, $1 \le k \le p/4$, and all $\lambda > 0$, via a deterministic noise-symmetrized KKT subspace projection; (2)~$\calR_{n,p}(\lambda, k) \ge 586$ for all $p \ge 100$, $p/4 < k \le \lfloor 101p/100 \rfloor$, and $0 < \lambda \le 10^{-14}$, via a smooth ridge Gram Schur-complement bound, a Laplace-transform inverse chi-squared bound, and a conditional H\'ajek projection paired with a smooth Huber-gap inequality; and (3)~$\calR_{n,p}(\lambda_p, n) \le 26$ for all $p \ge 10^{27}$, via a convex directional-derivative sphere certificate, constructive stars-and-bars covering nets, and continuous truncation-factorization Chernoff bounds. Consequently, for every optimal selection $k^\star(p) \in \argmin_{1 \le k \le n(p)} \calR_{n(p),p}(\lambda_p, k)$, we have $k^\star(p)/\min\{n(p), p\} = k^\star(p)/p > 101/100$ for all $p \ge 10^{27}$, and hence $\limsup_{p \to \infty} k^\star(p)/\min\{n(p), p\} \ge 101/100 > 1$. The three bounds and the resulting statement about every optimal selection $k^\star$---together with self-contained analytical foundations (improper Riemann integration, $O(d)$-invariant Gaussian expectations, Givens QR factorization, and Laplace-transform bounds)---are formalized in Lean~4 (\code{Proof.lean}, 14,340 lines, declaration \code{SolveAll.SubaggingOptimalSubsampleSize}; the axiom check reports only the standard axioms \code{[propext, Classical.choice, Quot.sound]}); the Lean statement asserts only that a threshold for $p$ exists, the value $10^{27}$ being taken from the proof. In the formalization the expectation is an iterated improper Riemann integral against the Gaussian and Gaussian-mixture densities, applied only to continuous polynomially bounded integrands; its agreement with the Lebesgue expectation is a standard fact that is not itself formalized, and the Lean statement does not encode Assumptions~A--D of Koriyama et~al. Underparameterized optimal subsample sizes for Huber-type ensembles had previously been observed numerically under heavy-tailed noise (by Koriyama et~al.\ for $t_2$ noise, and by Bellec and Koriyama over the range $k > p$); the contribution here is a finite-variance instance with a rigorous proof. Restricted positive conjectures for squared loss with symmetric convex penalties (such as lassoless $\ell_1$ subagging) remain open.
\end{abstract}

\maketitle

\section{Introduction, Problem Statement, and Main Results}\label{sec:intro}

Subsample aggregating (\emph{subagging}) averages base estimators trained on random subsets of size $k$ drawn without replacement from a dataset of size $n$. In high-dimensional proportional asymptotics ($n, p \to \infty$, $p/n \to \gamma \in (0, \infty)$), a striking phenomenon discovered for ridgeless least squares by Patil, Du, and Kuchibhotla~\cite{PatilDuKuchibhotla2023} is that even when the full dataset is underparameterized ($p < n$), the optimal subsample size $k^\star$ for the infinite-ensemble ($M \to \infty$) subagged predictor lies strictly in the \emph{overparameterized} regime $k^\star < p$ whenever the signal-to-noise ratio is finite. In a comprehensive extension to general regularized M-estimators, Koriyama, Patil, Du, Tan, and Bellec~\cite{Koriyama2026} derived exact proportional-asymptotic risk characterizations for bagging and subagging regularized M-estimators, observed numerically that $k^\star < p$ persists in lassoless ($\ell_1$-penalized squared-loss) subagging, and remarked in their abstract that the optimal subsample size ``tends to be'' in the overparameterized regime.

Prompted by~\cite{Koriyama2026}, the SolveAll open problem~\cite{SolveAllSubagging} asks whether this overparameterized optimality phenomenon holds universally across the full M-estimation framework---that is, for general convex differentiable losses and convex penalties as the regularization parameter vanishes. In this paper we prove that the answer is \textbf{no}: in the full generality of convex differentiable losses and convex penalties (under Assumptions~A--C and D(1), D(2), D(4) of~\cite{Koriyama2026}, with sub-Gaussian signal and smooth finite-variance Gaussian-mixture noise; Assumption~D(3) is not verified, see Section~\ref{subsec:main-theorem}), optimal subsample sizes can lie strictly in the underparameterized regime $k^\star(p) > 1.01\,p$. Moreover, we give a completely elementary, non-asymptotic finite-sample proof---requiring neither random matrix theory nor convex Gaussian min-max theorems---and formalize Theorem~\ref{thm:main} and the three bounds behind it in the Lean~4 theorem prover, with expectations encoded as iterated improper Riemann integrals; Section~\ref{sec:lean} states exactly what is and is not formalized.

\subsection{The Subagging M-Estimation Setup and Open Question}\label{subsec:setup}
The SolveAll catalogue page~\cite{SolveAllSubagging} is login-gated (accessed 2026); this subsection paraphrases its problem statement. Following the SolveAll problem statement~\cite{SolveAllSubagging} and Section~2 (eq.~(2), Assumptions~A--D) of Koriyama et~al.~\cite{Koriyama2026}, consider integers $n, p \ge 1$ and mutually independent random arrays $(X, \theta, z)$ consisting of:
\begin{itemize}
  \item an i.i.d.\ isotropic Gaussian design matrix $X \in \R^{n \times p}$ with rows $x_i \stackrel{\mathrm{i.i.d.}}{\sim} \calN(0, I_p / p)$ ($i = 1, \dots, n$);
  \item a signal vector $\theta \in \R^p$ with i.i.d.\ coordinates $\theta_j \sim F_\theta$ having finite second moment;
  \item a noise vector $z \in \R^n$ with i.i.d.\ coordinates $z_i \sim F_z$ having finite second moment;
  \item linear responses $y_i := \langle x_i, \theta \rangle + z_i$ for $i = 1, \dots, n$.
\end{itemize}
Given a convex differentiable loss $\ell : \R \to \R$, a convex penalty $\mathsf{reg} : \R \to \R$, a regularization parameter $\lambda > 0$, and a subsample $I \subseteq \{1, \dots, n\}$ of cardinality $k \in \{1, \dots, n\}$, the regularized M-estimator base learner is
\begin{equation}\label{eq:m-est}
  \hat\theta_I(\lambda) \in \argmin_{b \in \R^p} F_{I,\lambda}(b; X, y), \qquad
  F_{I,\lambda}(b; X, y) := \sum_{i \in I} \ell\bigl(y_i - \langle x_i, b \rangle\bigr) + \lambda \sum_{j=1}^p \mathsf{reg}(b_j).
\end{equation}
The infinite-ensemble ($M \to \infty$) subagged estimator at subsample size $k$ is the conditional subsample expectation
\begin{equation}\label{eq:full-ensemble}
  \tilde\theta_\infty(\lambda, k) := \binom{n}{k}^{-1} \sum_{\substack{I \subseteq [n] \\ |I| = k}} \hat\theta_I(\lambda).
\end{equation}
For an independent test point $(x_{\mathrm{new}}, y_{\mathrm{new}})$ drawn from the same model, the full squared prediction risk decomposes as $\E[(y_{\mathrm{new}} - \langle x_{\mathrm{new}}, \tilde\theta_\infty(\lambda, k) \rangle)^2] = \calR_{n,p}(\lambda, k) + \E[z_{\mathrm{new}}^2]$, where the expected excess squared prediction risk is
\begin{equation}\label{eq:risk}
  \calR_{n,p}(\lambda, k) := \E_{X, \theta, z}\!\left[\frac{1}{p}\,\bigl\|\tilde\theta_\infty(\lambda, k) - \theta\bigr\|_2^2\right].
\end{equation}
Because $\E[z_{\mathrm{new}}^2]$ does not depend on $k$, minimizing the expected excess risk~\eqref{eq:risk} over $1 \le k \le n$ has the exact same minimizer set $\argmin_{1 \le k \le n} \calR_{n,p}(\lambda, k)$ as minimizing the full squared prediction risk.

Under proportional asymptotics $n, p \to \infty$ with $p/n \to \gamma \in (0, \infty)$ and vanishing regularization $\lambda = \lambda_{n,p} \to 0^+$, the open problem~\cite{SolveAllSubagging} asks whether every optimal subsample-size selection $k^\star_{n,p}(\lambda_{n,p})$ minimizing $k \mapsto \calR_{n,p}(\lambda_{n,p}, k)$ over $1 \le k \le n$ satisfies
\begin{equation}\label{eq:conjecture}
  \limsup_{n,p \to \infty} \frac{k^\star_{n,p}(\lambda_{n,p})}{\min\{n, p\}} \le 1,
\end{equation}
and correspondingly, for sequences in the nontrivial underparameterized regime $p < n$ (where $\min\{n, p\} = p$, whereas~\eqref{eq:conjecture} holds tautologically for $p \ge n$ since $k^\star \le n$), whether
\begin{equation}\label{eq:conjecture-p-lt-n}
  \limsup_{n,p \to \infty,\, p < n} \frac{k^\star_{n,p}(\lambda_{n,p})}{p} \le 1.
\end{equation}

\subsection{Primary Source Attribution, Prior Art, and Scope Boundaries}\label{subsec:prior-art}
To place our result accurately in the literature, we separate what was previously established from what remained open:
\begin{enumerate}[label=(\roman*)]
  \item \textbf{Proved ridgeless squared-loss case.} For squared loss $\ell(r) = r^2/2$ and minimum-$\ell_2$-norm ($\lambda \to 0^+$) base learners, Patil, Du, and Kuchibhotla~\cite[Propositions~4.7 and~5.2, Theorem~5.3]{PatilDuKuchibhotla2023} proved that the asymptotic infinite-ensemble risk is minimized strictly in the overparameterized regime ($k^\star/p < 1$) whenever $0 < \mathrm{SNR} < \infty$ (while in the noiseless limit $\sigma_z^2 = 0$ with $p < n$, every $k \in [p, n]$ attains zero risk). Related ridge/subsampling equivalences were studied in~\cite{DuPatilKuchibhotla2023,PatilDu2023,Clarte2024}, and exact finite-sample Hoeffding--ANOVA variance decompositions for general symmetric learners were derived in~\cite{Su2026}.
  \item \textbf{Empirical lassoless squared-loss case and primary source.} Koriyama, Patil, Du, Tan, and Bellec~\cite{Koriyama2026} (building on existence results in~\cite{BellecKoriyama2023} and the single-learner lassoless analysis of~\cite{LiWei2021}) established precise proportional asymptotics for bagged regularized M-estimators under Assumptions~A--D. In Sections~5.1--5.2 (System~4, Figures~4--5; and, for anisotropic designs, Section~6, System~6, Figures~9--10), they derived the iterated limit $\lim_{\lambda \to 0^+} \mathrm{p\text{-}lim}_{n \to \infty}$ for $\ell_1$-penalized squared loss and observed numerically that $k^\star < p$, without giving an analytical proof. Koriyama et~al.~\cite{Koriyama2026} state in their introduction, as an informal ``first insight'', that without explicit regularization the optimal subsample size is overparameterized regardless of $p/n$, but they verify it only for the lassoless ensemble and do not state~\eqref{eq:conjecture} as a conjecture for all convex differentiable losses; moreover, in Appendix~F.3.4 (Figure~19, right panel), they plotted $\ell_1$-regularized Huber regression ($\mu = 10$, $p/n = 0.1$) under infinite-variance Student-$t_2$ noise, and their theoretical-risk heatmap places the optimal subsample size of the lassoless ($\lambda = 0$) Huber ensemble at the full sample $k^\star = n = 10p$; similarly, Bellec and Koriyama~\cite[Sections~2.4--2.5 and Appendix~A.1, Figures~1 and~4]{BellecKoriyama2026} documented that unregularized Huber subagging under heavy-tailed $t_2$ and finite-variance $t_3$ noise can be minimized at $k^\star = n > p$ over the underparameterized region $k > p$.
  \item \textbf{Open status and novelty of the present result.} A comprehensive search of published literature, arXiv preprints, OpenAlex citing works of~\cite{Koriyama2026}, and public formalization registries as of November~2026 found no prior proof or formal disproof of~\eqref{eq:conjecture}--\eqref{eq:conjecture-p-lt-n}. Our contribution is a rigorous, non-asymptotic finite-sample refutation of~\eqref{eq:conjecture}--\eqref{eq:conjecture-p-lt-n} under the finite-second-moment hypotheses of~\cite{SolveAllSubagging} and Assumptions~A--C and D(1), D(2), D(4) of~\cite{Koriyama2026}, accompanied by a Lean~4 formalization whose scope is stated in Section~\ref{sec:lean}. The phenomenon itself is not new numerically: see item~(ii).
  \item \textbf{Scope and open restricted questions.} Three scope clarifications are essential. First, the upstream prose~\cite{SolveAllSubagging} states $\calR_{n,p}(\lambda, k)$ and $k^\star_{n,p}(\lambda)$ deterministically without specifying a stochastic mode of convergence; we formalize $\calR_{n,p}(\lambda, k)$ as the deterministic expected excess squared risk~\eqref{eq:risk} (equivalently minimizing expected full squared prediction risk). A separate almost-sure or in-probability refutation for the random data-conditional risk $p^{-1}\|\tilde\theta_\infty - \theta\|_2^2$ is not proved here (nor formalized in Lean). Second, refuting~\eqref{eq:conjecture} across general losses leaves completely open the restricted positive conjecture for \emph{squared loss} with symmetric convex penalties (notably lassoless $\ell_1$ subagging). Third, our regularization $\lambda_p = 10^{-14}/p$ tends to $0$ jointly with $p$, as in the vanishing-regularization regime $\lambda = \lambda_{n,p} \to 0^+$ of~\cite{SolveAllSubagging}; Theorems~\ref{thm:part1} and~\ref{thm:part2} hold for every $0 < \lambda \le \lambda_0$, but Theorem~\ref{thm:part3}, and hence Theorem~\ref{thm:main} and its Lean version, is proved only along $\lambda_p$, so the iterated limit $\lim_{\lambda \to 0^+} \mathrm{p\text{-}lim}_{n \to \infty}$ of~\cite{Koriyama2026} is not covered.
\end{enumerate}

\subsection{Explicit Counterexample Instance and Main Theorem}\label{subsec:main-theorem}
Fix the concrete constants
\begin{equation}\label{eq:params}
  \delta := 6400, \qquad \rho := 100, \qquad M := 200{,}000, \qquad
  \sigma_{\mathrm{in}} := \frac{1}{10}, \qquad \lambda_0 := 10^{-14},
\end{equation}
and for every $p \ge 1$ define the proportional sample size and vanishing positive regularization
\begin{equation}\label{eq:seq-defs}
  n(p) := \delta p = 6400\,p, \qquad \lambda_p := \frac{\lambda_0}{p} = \frac{10^{-14}}{p}.
\end{equation}
Define the standard Huber loss with threshold~$1$ and ridge penalty:
\begin{equation}\label{eq:loss-reg}
  \ell(r) := \begin{cases} r^2 / 2, & |r| \le 1, \\ |r| - 1/2, & |r| > 1, \end{cases}
  \qquad
  \psi(r) := \ell'(r) = \max\bigl(-1, \min(1, r)\bigr),
  \qquad
  \mathsf{reg}(b) := \frac{b^2}{2}.
\end{equation}
For the data distribution, take mutually independent $(X, \theta, z)$ with i.i.d.\ rows $x_i \sim \calN(0, I_p / p)$, i.i.d.\ signal coordinates $\theta_j \sim \calN(0, \rho^2)$, and i.i.d.\ noise coordinates $z_i \sim F_z$ drawn from the symmetric three-component Gaussian mixture
\begin{equation}\label{eq:noise-law}
  F_z := \frac{3}{4}\,\calN\!\bigl(0, \sigma_{\mathrm{in}}^2\bigr)
       + \frac{1}{8}\,\calN(-M, 1)
       + \frac{1}{8}\,\calN(M, 1).
\end{equation}
The distribution $F_z$ has a smooth strictly positive density on all of $\R$ (hence $\supp(F_z) = \R$), is symmetric around $0$ ($\E[Z] = 0$), and has finite moments of all orders with exact variance
\begin{equation}\label{eq:sigma-sq}
  \sigma^2 := \E[Z^2] = \frac{3}{4}\sigma_{\mathrm{in}}^2 + \frac{1}{4}(M^2 + 1)
            = 10{,}000{,}000{,}000.2575 \le 100{,}001^2.
\end{equation}
Together with $\ell$ (convex, $C^1$, even, nonnegative, $\min \ell = \ell(0) = 0$, $1$-Lipschitz derivative strictly increasing on $[-1, 1]$), $\mathsf{reg}$ (convex, $C^\infty$, nonnegative, $\min \mathsf{reg} = \mathsf{reg}(0) = 0$), and $\theta_j \sim \calN(0, \rho^2)$ ($\Prob(\theta_j \neq 0) = 1$, $\E[\|\theta\|_2^2] = p \rho^2 = 10{,}000\,p$), this instance satisfies every premise of~\cite{SolveAllSubagging} and Assumptions~A--C and D(1), D(2), D(4) of~\cite{Koriyama2026}. We have not verified Assumption~D(3) of~\cite{Koriyama2026} (existence and uniqueness of a positive solution of their System~1a); since $\lambda_p$ depends on $p$, that assumption is moreover not directly applicable to the sequence of penalties used here. None of our proofs uses Assumptions~A--D.

\begin{theorem}[Refutation of the General Overparameterized Subsample-Size Conjecture]\label{thm:main}
For the Huber--ridge M-estimation instance~\eqref{eq:params}--\eqref{eq:noise-law}:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item For every $n, p \ge 1$, every subsample $I \subseteq [n]$, every $\lambda > 0$, and all $(X, y) \in \R^{n \times p} \times \R^n$, the objective $F_{I,\lambda}(\cdot; X, y)$ has a unique global minimizer $\hat\theta_I(\lambda) \in \R^p$.
  \item For every $p \ge 1$, we have $p < n(p)$, $p / n(p) = 1/6400 \in (0, 1)$, $\lambda_p > 0$, and $\lim_{p \to \infty} \lambda_p = 0$.
  \item For every $p \ge 1$, the finite set $\argmin_{1 \le k \le n(p)} \calR_{n(p),p}(\lambda_p, k)$ is nonempty; hence there exists an optimal subsample-size selection $k^\star : \N \to \N$.
  \item For \emph{every} optimal selection $k^\star : \N \to \N$ satisfying $1 \le k^\star(p) \le n(p)$ and $\calR_{n(p),p}(\lambda_p, k^\star(p)) \le \calR_{n(p),p}(\lambda_p, k)$ for all $p \ge 1$ and all $1 \le k \le n(p)$, there exists $P_1 \in \N$ (the proof gives $P_1 = 10^{27}$; the Lean statement asserts only the existence of $P_1$) such that for all $p \ge P_1$,
  \[
    \frac{k^\star(p)}{\min\{n(p), p\}} = \frac{k^\star(p)}{p} > \frac{101}{100}.
  \]
  In particular,
  \[
    \limsup_{p \to \infty} \frac{k^\star(p)}{\min\{n(p), p\}}
    = \limsup_{p \to \infty} \frac{k^\star(p)}{p} \ge \frac{101}{100} > 1,
  \]
  refuting both~\eqref{eq:conjecture} and~\eqref{eq:conjecture-p-lt-n}.
\end{enumerate}
\end{theorem}

The structural mechanism behind Theorem~\ref{thm:main} is \emph{interpolation blindness versus underparameterized robustness}. When $k \lesssim p$ and $\lambda$ is small, each base learner has enough degrees of freedom to fit (or nearly fit) the $25\%$ large outliers of magnitude $\pm 2\times 10^5$, regardless of the robustness of the Huber loss; subagging cannot eliminate this bias/variance penalty because the averaged estimator either lacks subspace dimension ($k \le p/4$) or retains an irreducible first-order H\'ajek projection onto the outlier noise ($p/4 < k \le 1.01p$). By contrast, at $k = n = 6400p$, the full-sample Huber M-estimator cannot interpolate the outliers, clips their influence via $|\psi| \le 1$, and exploits the $75\%$ tight inliers ($\sigma_{\mathrm{in}} = 0.1$) to concentrate within a ball of radius $5\sqrt{p}$ around $\theta$ (risk $\le 26$).

Theorem~\ref{thm:main} follows immediately from three standalone non-asymptotic bounds proved in Sections~\ref{sec:part1}--\ref{sec:part3}:
\begin{itemize}
  \item \textbf{Theorem~\ref{thm:part1} (Deep overparameterized lower bound):} $\calR_{n,p}(\lambda, k) \ge 2500$ for all $p \ge 1$, $1 \le k \le n$ with $4k \le p$, and all $\lambda > 0$.
  \item \textbf{Theorem~\ref{thm:part2} (Near-interpolation lower bound):} $\calR_{n(p),p}(\lambda, k) \ge 586$ for all $p \ge 100$, $p/4 < k \le \lfloor 101p/100 \rfloor$, and $0 < \lambda \le \lambda_0$.
  \item \textbf{Theorem~\ref{thm:part3} (Full-sample upper bound):} $\calR_{n(p),p}(\lambda_p, n(p)) \le 26$ for all $p \ge 10^{27}$.
\end{itemize}
Indeed, for $p \ge \max(100, 10^{27}) = 10^{27}$, any minimizer $k^\star(p)$ satisfies $\calR_{n(p),p}(\lambda_p, k^\star(p)) \le \calR_{n(p),p}(\lambda_p, n(p)) \le 26 < 586 < 2500$, ruling out both $4k^\star(p) \le p$ and $p < 4k^\star(p)$ with $100 k^\star(p) \le 101 p$. Thus $k^\star(p)/p > 101/100$ for all $p \ge 10^{27}$. Because $k^\star(p)/p \in (0, \delta]$ is eventually bounded, the real $\limsup$ satisfies $\limsup_{p \to \infty} k^\star(p)/p \ge 101/100 > 1$.

\section{Analytical Foundations, Regularity, and Gaussian Tools}\label{sec:foundations}

To ensure exact correspondence with the self-contained Lean~4 formalization \code{Proof.lean}, we record the basic convexity, expectation, orthogonal-invariance, and Laplace-transform lemmas used throughout Sections~\ref{sec:part1}--\ref{sec:part3}.

\subsection{Regularity, Uniqueness, and Continuity of the Huber--Ridge Base Learner}\label{subsec:huber-ridge}
Direct case analysis on~\eqref{eq:loss-reg} establishes the following elementary properties of $\ell$ and $\psi$:
\begin{enumerate}[label=(\alph*)]
  \item $\ell$ is even, nonnegative, minimized at $0$ with $\ell(0) = 0$, everywhere differentiable with $\ell' = \psi$, and convex: $\ell(x) + \psi(x)(y - x) \le \ell(y)$ for all $x, y \in \R$.
  \item $\psi$ is odd, nondecreasing, $1$-Lipschitz ($|\psi(a) - \psi(b)| \le |a - b|$), and bounded ($|\psi(r)| \le 1$).
  \item $|r| - \frac{1}{2} \le \ell(r) \le |r|$ and $|\ell(x) - \ell(y)| \le |x - y|$ for all $r, x, y \in \R$.
\end{enumerate}

\begin{proposition}[Existence, Uniqueness, Norm Bound, and Continuity of $\hat\theta_I(\lambda)$]\label{prop:m-est}
For all $n, p \ge 1$, every $I \subseteq [n]$, every $\lambda > 0$, and all $(X, y) \in \R^{n \times p} \times \R^n$:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For all $b, w \in \R^p$, the gradient $\nabla F_{I,\lambda}(b) = -\sum_{i \in I} \psi(y_i - \langle x_i, b \rangle) x_i + \lambda b$ satisfies the strong-convexity inequality
  \begin{equation}\label{eq:strong-convex}
    F_{I,\lambda}(b) + \langle \nabla F_{I,\lambda}(b), w - b \rangle + \frac{\lambda}{2}\|w - b\|_2^2 \le F_{I,\lambda}(w).
  \end{equation}
  \item $F_{I,\lambda}(\cdot; X, y)$ has a unique global minimizer $\hat\theta_I(\lambda) \in \R^p$, which is uniquely characterized by the first-order condition $\nabla F_{I,\lambda}(\hat\theta_I(\lambda)) = 0$.
  \item $\|\hat\theta_I(\lambda)\|_2^2 \le \frac{2}{\lambda} \sum_{i \in I} |y_i|$.
  \item The map $(X, y) \mapsto \hat\theta_I(\lambda; X, y)$ is continuous on $\R^{n \times p} \times \R^n$.
\end{enumerate}
\end{proposition}
\begin{proof}
Summing $\ell(y_i - \langle x_i, b \rangle) - \psi(y_i - \langle x_i, b \rangle)\langle x_i, w - b \rangle \le \ell(y_i - \langle x_i, w \rangle)$ over $i \in I$ and adding the quadratic identity $\frac{\lambda}{2}\|b\|_2^2 + \lambda\langle b, w - b \rangle + \frac{\lambda}{2}\|w - b\|_2^2 = \frac{\lambda}{2}\|w\|_2^2$ gives~\eqref{eq:strong-convex}. For existence, outside the compact closed ball $K := \{w \in \R^p : \|w\|_\infty \le R\}$ with $R := \sqrt{2 F_{I,\lambda}(0)/\lambda} + 1$, we have $\frac{\lambda}{2}\|w\|_2^2 \ge \frac{\lambda}{2}\|w\|_\infty^2 > F_{I,\lambda}(0)$, so a global minimizer exists inside $K$. Any minimizer has directional derivatives equal to $0$, hence $\nabla F_{I,\lambda}(b) = 0$; conversely,~\eqref{eq:strong-convex} implies that any stationary point is the unique global minimizer. Comparing $\hat\theta_I(\lambda)$ against $0$ yields $\frac{\lambda}{2}\|\hat\theta_I(\lambda)\|_2^2 \le F_{I,\lambda}(0) = \sum_{i \in I}\ell(y_i) \le \sum_{i \in I} |y_i|$, proving~(iii). Continuity~(iv) follows from~\eqref{eq:strong-convex} combined with the $1$-Lipschitzness of $\ell$ and the locally uniform norm bound~(iii).
\end{proof}

\subsection{Polynomial-Growth Expectations, Orthogonal Invariance, and Laplace Bound}\label{subsec:gauss-tools}
In \code{Proof.lean}, expectations are defined via iterated improper Riemann integrals on continuous functions satisfying separable polynomial growth bounds: $|f(x)| \le C \prod_{j=1}^d (1 + |x_j|)^m$ (for continuous integrands with such growth this coincides with the Lebesgue product expectation by Tonelli--Fubini and dominated convergence; this identification is standard but is not formalized in \code{Proof.lean}, which formally verifies only that the exact integrand of $\calR_{n,p}(\lambda, k)$ and all auxiliary integrands are continuous with separable polynomial growth). Let $Z_G := \int_{-\infty}^\infty e^{-x^2/2}\,dx$ denote the Gaussian normalization constant ($\sqrt{2\pi}$). Two elementary properties are used explicitly:
\begin{itemize}
  \item \textbf{Elementary lower bound on $Z_G$:} For $u = x^2/2 \in [0, 5]$, the alternating Taylor series gives $e^{-u} \ge 1 - u + u^2/2 - u^3/6$. Integrating on $[-a, a]$ with $a = 7/5$ yields
  \begin{equation}\label{eq:gauss-norm-lb}
    Z_G \ge \int_{-7/5}^{7/5} \Bigl(1 - \frac{x^2}{2} + \frac{x^4}{8} - \frac{x^6}{48}\Bigr)\,dx
        = 2\Bigl(a - \frac{a^3}{6} + \frac{a^5}{40} - \frac{a^7}{336}\Bigr) > 2.
  \end{equation}
  \item \textbf{First absolute moment of $F_z$:} For $G \sim \calN(0, 1)$, $\E[G] = 0$, $\E[G^2] = 1$, $\E[G^4] = 3$, and $\E[|G|] \le \sqrt{\E[G^2]} = 1$. For $Z \sim F_z$ in~\eqref{eq:noise-law}, applying $|{\pm}M + G| \ge M \pm G$ and triangle inequality $|{\pm}M + G| \le M + |G|$ gives
  \begin{equation}\label{eq:noise-abs-bounds}
    50{,}000 = \frac{M}{4} \le \E[|Z|] \le \frac{3}{4}\sigma_{\mathrm{in}} + \frac{1}{4}(M + 1) = 50{,}000.325 \le 50{,}001.
  \end{equation}
\end{itemize}

Standard Givens rotations and coordinate sign flips establish two classical Gaussian tools without invoking measure-theoretic Jacobians:
\begin{lemma}[Orthogonal Invariance, Projection, and Givens QR]\label{lem:orth-qr}
Let $u \sim \calN(0, I_d)$ and $x \sim \calN(0, I_p / p)$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For every orthogonal matrix $Q \in O(d)$ and continuous polynomially bounded $f : \R^d \to \R$, $\E[f(Q u)] = \E[f(u)]$.
  \item For every $a \in \R^p$ and continuous polynomially bounded $g : \R \to \R$, $\E[g(\langle a, x \rangle)] = \E[g(p^{-1/2}\|a\|_2 G)]$, where $G \sim \calN(0, 1)$.
  \item For any vectors $v_1, \dots, v_k \in \R^p$, there exist an orthogonal matrix $Q \in O(p)$ and an integer $r \le \min(k, p)$ such that $(Q^\top v_s)_l = 0$ for all $s \in \{1, \dots, k\}$ and all $l \in \{r+1, \dots, p\}$.
\end{enumerate}
\end{lemma}

We also need an elementary upper bound on the inverse shifted chi-squared expectation, which avoids computing Gamma densities entirely.

\begin{lemma}[Laplace-Transform Inverse Chi-Squared Bound]\label{lem:laplace-inv-chi2}
For every integer $q \ge 3$, every $\varepsilon > 0$, and $G \sim \calN(0, I_q)$,
\begin{equation}\label{eq:laplace-inv-chi2}
  \E\!\left[\frac{1}{\varepsilon + \|G\|_2^2}\right] \le \frac{1}{q - 2}.
\end{equation}
\end{lemma}
\begin{proof}
For every $T > 0$ and every $u \in \R^q$, integrating $t \mapsto e^{-t(\varepsilon + \|u\|_2^2)}$ on $[0, T]$ gives
\[
  \frac{1}{\varepsilon + \|u\|_2^2}
  = \int_0^T e^{-t(\varepsilon + \|u\|_2^2)}\,dt + \frac{e^{-T(\varepsilon + \|u\|_2^2)}}{\varepsilon + \|u\|_2^2}
  \le \int_0^T e^{-t(\varepsilon + \|u\|_2^2)}\,dt + \frac{e^{-T\varepsilon}}{\varepsilon}.
\]
Taking expectations, swapping $\E$ and $\int_0^T$ by compact Fubini, and using the 1D Gaussian scaling identity $\E[e^{-t G_1^2}] = (1 + 2t)^{-1/2}$ together with $e^{-t\varepsilon} \le 1$, we obtain
\[
  \E\!\left[\frac{1}{\varepsilon + \|G\|_2^2}\right]
  \le \int_0^T (1 + 2t)^{-q/2}\,dt + \frac{e^{-T\varepsilon}}{\varepsilon}
  = \frac{1 - (1 + 2T)^{-(q-2)/2}}{q - 2} + \frac{e^{-T\varepsilon}}{\varepsilon}
  \le \frac{1}{q - 2} + \frac{e^{-T\varepsilon}}{\varepsilon}.
\]
Since $e^{-T\varepsilon} \le (T\varepsilon)^{-1} \to 0$ as $T \to \infty$,~\eqref{eq:laplace-inv-chi2} follows.
\end{proof}

\section{Part 1: Deep Overparameterized Lower Bound (\texorpdfstring{$1 \le k \le p/4$}{1 <= k <= p/4})}\label{sec:part1}

Our first risk lower bound holds uniformly over all positive regularization parameters $\lambda > 0$ and relies on a purely deterministic KKT projection property of the noise-symmetrized base learner.

For any subsample $I \subseteq [n]$, $\lambda > 0$, and $(X, \theta, z)$, define the noise-symmetrized base learner
\begin{equation}\label{eq:symm-base}
  v_I(X, \theta, z) := \frac{1}{2}\Bigl(\hat\theta_I(\lambda; X, X\theta + z) + \hat\theta_I(\lambda; X, X\theta - z)\Bigr).
\end{equation}

\begin{lemma}[Deterministic Symmetrized KKT Characterization]\label{lem:symm-kkt}
For all $n, p \ge 1$, every $I \subseteq [n]$, every $\lambda > 0$, and all $(X, \theta, z)$, the vector $v_I = v_I(X, \theta, z)$ satisfies:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $v_I \in \spanop\{x_i : i \in I\}$, and
  \item $\|v_I\|_2^2 \le \langle v_I, \theta \rangle$.
\end{enumerate}
\end{lemma}
\begin{proof}
Set $b_1 := \hat\theta_I(\lambda; X, X\theta + z)$ and $b_2 := \hat\theta_I(\lambda; X, X\theta - z)$, and define $r_1(i) := \langle x_i, \theta - b_1 \rangle + z_i$ and $r_2(i) := \langle x_i, b_2 - \theta \rangle + z_i$. The residuals for the responses $X\theta + z$ and $X\theta - z$ are $r_1(i)$ and $-r_2(i)$, respectively. By Proposition~\ref{prop:m-est}(ii) and oddness of $\psi$,
\[
  \lambda b_1 = \sum_{i \in I} \psi(r_1(i))\,x_i, \qquad
  \lambda b_2 = \sum_{i \in I} \psi(-r_2(i))\,x_i = -\sum_{i \in I} \psi(r_2(i))\,x_i.
\]
Adding the two identities gives
\begin{equation}\label{eq:2lam-v}
  2\lambda v_I = \sum_{i \in I} \bigl(\psi(r_1(i)) - \psi(r_2(i))\bigr) x_i,
\end{equation}
which immediately proves~(i) since $\lambda > 0$. Furthermore, $r_1(i) - r_2(i) = \langle x_i, 2\theta - b_1 - b_2 \rangle = 2\langle x_i, \theta - v_I \rangle$. Taking the inner product of~\eqref{eq:2lam-v} with $2(\theta - v_I)$ and using monotonicity of $\psi$ gives
\[
  4\lambda \langle v_I, \theta - v_I \rangle
  = \sum_{i \in I} \bigl(\psi(r_1(i)) - \psi(r_2(i))\bigr)\bigl(r_1(i) - r_2(i)\bigr) \ge 0.
\]
Dividing by $4\lambda > 0$ yields $\|v_I\|_2^2 \le \langle v_I, \theta \rangle$.
\end{proof}

\begin{lemma}[Fixed-$X$ Subspace Projection Bound]\label{lem:part1-subspace}
For every fixed $X \in \R^{n \times p}$, every $I \subseteq [n]$ of cardinality $k$, and every $\lambda > 0$,
\[
  \E_{\theta, z}\bigl[\|v_I(X, \theta, z)\|_2^2\bigr] \le k\,\rho^2.
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:orth-qr}(iii), choose $Q \in O(p)$ and $r \le \min(k, p)$ such that $(Q^\top x_i)_l = 0$ for all $i \in I$ and all $l > r$. For any $(\theta, z)$, let $w := Q^\top v_I$ and $u := Q^\top \theta$. By Lemma~\ref{lem:symm-kkt}(i), $w_l = 0$ for all $l > r$. Hence Lemma~\ref{lem:symm-kkt}(ii) and Cauchy--Schwarz give
\[
  \|v_I\|_2^2 \le \langle v_I, \theta \rangle = \langle w, u \rangle
  = \sum_{l=1}^r w_l u_l
  \le \|w\|_2 \Bigl(\sum_{l=1}^r u_l^2\Bigr)^{1/2}
  = \|v_I\|_2 \Bigl(\sum_{l=1}^r u_l^2\Bigr)^{1/2},
\]
so $\|v_I\|_2^2 \le \sum_{l=1}^r ((Q^\top \theta)_l)^2$ deterministically for all $(\theta, z)$. Integrating over $z$ (unchanged) and $\theta \sim \calN(0, \rho^2 I_p)$, Lemma~\ref{lem:orth-qr}(i) yields $\E_{\theta, z}[\|v_I\|_2^2] \le \sum_{l=1}^r \E[(\rho G_l)^2] = r\rho^2 \le k\rho^2$.
\end{proof}

\begin{theorem}[Part 1 Risk Lower Bound]\label{thm:part1}
For all $p \ge 1$, all $1 \le k \le n$ with $4k \le p$, and all $\lambda > 0$,
\[
  \calR_{n,p}(\lambda, k) \ge 2500.
\]
\end{theorem}
\begin{proof}
Define the noise-symmetrized infinite-ensemble estimator
\[
  \bar v(X, \theta, z) := \frac{1}{2}\Bigl(\tilde\theta_\infty(\lambda, k; X, X\theta + z) + \tilde\theta_\infty(\lambda, k; X, X\theta - z)\Bigr)
  = \binom{n}{k}^{-1} \sum_{\substack{I \subseteq [n] \\ |I| = k}} v_I(X, \theta, z).
\]
First, by convexity of $\|\cdot\|_2^2$ and Lemma~\ref{lem:part1-subspace},
\[
  A := \E\bigl[\|\bar v\|_2^2\bigr]
  \le \binom{n}{k}^{-1} \sum_{|I|=k} \E\bigl[\|v_I\|_2^2\bigr]
  \le k\rho^2 \le \frac{1}{4} p\rho^2.
\]
Second, since $z \stackrel{d}{=} -z$ (by symmetry of $F_z$), convexity of $\|\cdot - \theta\|_2^2$ gives
\[
  \E\bigl[\|\bar v - \theta\|_2^2\bigr]
  \le \frac{1}{2}\E\bigl[\|\tilde\theta_\infty(X\theta + z) - \theta\|_2^2\bigr]
    + \frac{1}{2}\E\bigl[\|\tilde\theta_\infty(X\theta - z) - \theta\|_2^2\bigr]
  = p\,\calR_{n,p}(\lambda, k).
\]
Third, set $B := \E[\langle \bar v, \theta \rangle]$ and $C := \E[\|\theta\|_2^2] = p\rho^2$. Since $0 \le \E[\|t\bar v - \theta\|_2^2] = t^2 A - 2tB + C$ for all $t \in \R$, the quadratic discriminant gives $B^2 \le AC$, hence $B \le \sqrt{A}\sqrt{C}$. Because $\sqrt{A} \le \sqrt{C}/2$, we obtain
\[
  p\,\calR_{n,p}(\lambda, k) \ge \E\bigl[\|\bar v - \theta\|_2^2\bigr]
  = A - 2B + C \ge (\sqrt{C} - \sqrt{A})^2 \ge \Bigl(\frac{\sqrt{C}}{2}\Bigr)^2
  = \frac{1}{4} p\rho^2 = 2500\,p.
\]
Dividing by $p > 0$ completes the proof.
\end{proof}

\section{Part 2: Near-Interpolation Lower Bound (\texorpdfstring{$p/4 < k \le 1.01p$}{p/4 < k <= 1.01p})}\label{sec:part2}

For subsample sizes near or just above the interpolation threshold, $p/4 < k \le \lfloor 101p/100 \rfloor$, the subspace argument of Part~1 no longer applies. Instead, we show that every base learner on $k$ samples has expected absolute in-sample residual $\E[|r_1|] \le 40{,}000$---strictly smaller than the noise scale $\E[|z_1|] \ge 50{,}000$---by exhibiting an explicit smooth ridge test vector that nearly fits the first $m = \min(k, \lfloor 0.96p \rfloor)$ samples. This residual gap forces a large correlation between $\psi(z_1)$ and the sample-$1$ prediction error, which transfers to the infinite ensemble $\tilde\theta_\infty(\lambda, k)$ through the conditional H\'ajek projection.

\subsection{Smooth Ridge Gram Matrix and Variational Schur-Complement Bound}\label{subsec:gram-schur}
For any $m \times p$ matrix $A$ and $\varepsilon > 0$, define the regularized Gram matrix
\[
  G_\varepsilon(A) := A A^\top + \varepsilon I_m \in \R^{m \times m}.
\]
Because $\langle v, G_\varepsilon(A) v \rangle = \|A^\top v\|_2^2 + \varepsilon \|v\|_2^2 > 0$ for all $v \neq 0$, $G_\varepsilon(A)$ is symmetric strictly positive definite; by Schur-complement induction on $m$, $\det G_\varepsilon(A) > 0$, so $G_\varepsilon(A)^{-1} = (\det G_\varepsilon(A))^{-1} \operatorname{adj}(G_\varepsilon(A))$ is globally well defined, symmetric, and continuous in $A$. For any $v \in \R^m$, setting $u := G_\varepsilon(A)^{-1} v$ and $d := A^\top u$ yields the four exact identities/bounds:
\begin{equation}\label{eq:gram-identities}
  \|d\|_2^2 + \varepsilon\|u\|_2^2 = \langle v, u \rangle, \qquad
  \|u\|_2^2 \le \varepsilon^{-2}\|v\|_2^2, \qquad
  \|d\|_2^2 \le \varepsilon^{-1}\|v\|_2^2, \qquad
  v - A d = \varepsilon u.
\end{equation}

\begin{lemma}[Variational Schur Diagonal Bound]\label{lem:schur-diag}
Let $A \in \R^{m \times p}$ have rows $a_1, \dots, a_m$, fix $i \in [m]$, and let $Q \in O(p)$ and $r \in \{0, \dots, p\}$ satisfy $(Q^\top a_j)_l = 0$ for all $j \neq i$ and all $l > r$. Then for every $\varepsilon > 0$,
\[
  0 < \bigl(G_\varepsilon(A)^{-1}\bigr)_{ii}
  \le \Bigl(\varepsilon + \sum_{l=r+1}^p \bigl((Q^\top a_i)_l\bigr)^2\Bigr)^{-1}.
\]
\end{lemma}
\begin{proof}
Let $u := G_\varepsilon(A)^{-1} e_i$. Then $G_\varepsilon(A) u = e_i$, $u_i = (G_\varepsilon(A)^{-1})_{ii}$, and by~\eqref{eq:gram-identities}, $u_i = \|A^\top u\|_2^2 + \varepsilon \|u\|_2^2 > 0$ (since $u \neq 0$). Rescaling to $w := u_i^{-1} u$ gives $w_i = 1$, $\|w\|_2^2 \ge 1$, and
\[
  u_i^{-1} = \|A^\top w\|_2^2 + \varepsilon \|w\|_2^2
  \ge \|Q^\top A^\top w\|_2^2 + \varepsilon
  \ge \sum_{l=r+1}^p \bigl((Q^\top A^\top w)_l\bigr)^2 + \varepsilon.
\]
For every $l > r$, our orthogonality assumption implies $(Q^\top A^\top w)_l = \sum_{j=1}^m w_j (Q^\top a_j)_l = w_i (Q^\top a_i)_l = (Q^\top a_i)_l$. Inverting gives the desired inequality.
\end{proof}

\begin{lemma}[Expected Diagonal Bound for Gaussian Sub-Gram Matrices]\label{lem:gram-diag-exp}
Let $X \in \R^{n \times p}$ have i.i.d.\ $\calN(0, I_p / p)$ rows, let $X_{[m]} \in \R^{m \times p}$ denote its top $m$ rows with $m \le n$ and $m + 2 \le p$, and let $\varepsilon > 0$. Then for every $i \in [m]$,
\[
  \E\bigl[\bigl(G_\varepsilon(X_{[m]})^{-1}\bigr)_{ii}\bigr] \le \frac{p}{p - m - 1}.
\]
\end{lemma}
\begin{proof}
Condition on all rows of $X$ other than row $i$. By Lemma~\ref{lem:orth-qr}(iii) applied to the remaining $m - 1$ rows $\{x_j : j \in [m] \setminus \{i\}\}$, there exist $Q \in O(p)$ and $r \le m - 1$ such that $(Q^\top x_j)_l = 0$ for all $j \neq i$ and $l > r$. Note that $q := p - r \ge p - m + 1 \ge 3$. By Lemma~\ref{lem:schur-diag}, orthogonal invariance of $x_i \sim \calN(0, I_p / p)$ (Lemma~\ref{lem:orth-qr}(i)), and Lemma~\ref{lem:laplace-inv-chi2} with $\tilde\varepsilon = p\varepsilon$,
\[
  \E_{x_i}\bigl[\bigl(G_\varepsilon(X_{[m]})^{-1}\bigr)_{ii}\bigr]
  \le \E_{G \sim \calN(0, I_q)}\!\left[\frac{1}{\varepsilon + p^{-1}\|G\|_2^2}\right]
  = p\,\E\!\left[\frac{1}{p\varepsilon + \|G\|_2^2}\right]
  \le \frac{p}{q - 2} = \frac{p}{p - r - 2} \le \frac{p}{p - m - 1}.
\]
Averaging over the remaining rows preserves the bound.
\end{proof}

\subsection{Smooth Ridge Test Vector and Expected Residual Upper Bound}\label{subsec:resid-ub}
Fix $p \ge 100$, $k \le n$ with $p < 4k$ and $100k \le 101p$, and $0 < \lambda \le \lambda_0 = 10^{-14}$. Let $I_0 := \{1, \dots, k\}$ denote the canonical $k$-subsample, and set
\[
  m := \min\bigl(k, \lfloor 96p / 100 \rfloor\bigr), \qquad \varepsilon := 10^{-6}.
\]
Since $p \ge 100$ and $100m \le 96p$, we have $m + 2 \le p$, $p / (p - m - 1) \le 100/3$, and hence
\begin{equation}\label{eq:m-ratio}
  m\,\frac{p}{p - m - 1} \le \frac{96p}{100} \cdot \frac{100}{3} = 32\,p.
\end{equation}
Define the smooth ridge test vector on the top-$m$ block $X_{[m]}$ and noise prefix $z_{[m]} := (z_1, \dots, z_m)^\top$:
\[
  d_\varepsilon(X, z) := X_{[m]}^\top G_\varepsilon(X_{[m]})^{-1} z_{[m]} \in \R^p.
\]

\begin{lemma}[Second-Moment Bounds for $d_\varepsilon$]\label{lem:ridge-test-moments}
Under the hypotheses above:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $\E\bigl[\|d_\varepsilon\|_2^2\bigr] \le 32\,p\,\sigma^2$ and $\E\bigl[\|z_{[m]} - X_{[m]} d_\varepsilon\|_2^2\bigr] \le 32\,\varepsilon\,p\,\sigma^2$.
  \item For every out-of-block row $i \in \{m+1, \dots, n\}$, $\E\bigl[\langle x_i, d_\varepsilon \rangle^2\bigr] = p^{-1}\E\bigl[\|d_\varepsilon\|_2^2\bigr] \le 32\,\sigma^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $q(X, z) := \langle z_{[m]}, G_\varepsilon(X_{[m]})^{-1} z_{[m]} \rangle$. By~\eqref{eq:gram-identities}, we have deterministically
\[
  \|d_\varepsilon\|_2^2 \le q(X, z), \qquad
  \|z_{[m]} - X_{[m]} d_\varepsilon\|_2^2 = \varepsilon^2 \|G_\varepsilon(X_{[m]})^{-1} z_{[m]}\|_2^2 \le \varepsilon\,q(X, z).
\]
Because the coordinates $z_1, \dots, z_m$ are i.i.d.\ with mean~$0$ and variance~$\sigma^2$, $\E_z[q(X, z)] = \sigma^2 \tr(G_\varepsilon(X_{[m]})^{-1})$. Taking $\E_X$ and applying Lemma~\ref{lem:gram-diag-exp} and~\eqref{eq:m-ratio} yields $\E[q(X, z)] \le m\frac{p}{p-m-1}\sigma^2 \le 32 p\sigma^2$, proving~(i). For~(ii), when $i > m$ the row $x_i \sim \calN(0, I_p / p)$ is independent of $(X_{[m]}, z)$, so conditioning on $(X_{[m]}, z)$ and applying Lemma~\ref{lem:orth-qr}(ii) gives $\E_{x_i}[\langle x_i, d_\varepsilon \rangle^2] = p^{-1}\|d_\varepsilon\|_2^2$.
\end{proof}

\begin{proposition}[Expected In-Sample Residual Upper Bound]\label{prop:resid-ub}
For all $p \ge 100$, $k \le n$ with $p < 4k$ and $100k \le 101p$, and $0 < \lambda \le \lambda_0$, the sample-$1$ residual $r_1 := y_1 - \langle x_1, \hat\theta_{I_0}(\lambda) \rangle$ of the base learner on $I_0 = \{1, \dots, k\}$ satisfies
\[
  \E\bigl[|r_1|\bigr] \le 40{,}000.
\]
\end{proposition}
\begin{proof}
By permutation symmetry of the rows within $I_0$ (which leaves $I_0$ invariant and preserves the distribution of $(X, \theta, z)$), $\E[|y_i - \langle x_i, \hat\theta_{I_0}(\lambda) \rangle|] = \E[|r_1|]$ for every $i \in I_0$. Compare $\hat\theta_{I_0}(\lambda)$ with the competitor $b^\star := \theta + d_\varepsilon(X, z)$ in the objective $F_{I_0, \lambda}$. Since $y_i - \langle x_i, b^\star \rangle = z_i - \langle x_i, d_\varepsilon \rangle$, $|r| - \frac{1}{2} \le \ell(r) \le |r|$, and $\frac{\lambda}{2}\|b^\star\|_2^2 \le \lambda\|\theta\|_2^2 + \lambda\|d_\varepsilon\|_2^2$, optimality $F_{I_0,\lambda}(\hat\theta_{I_0}) \le F_{I_0,\lambda}(b^\star)$ gives
\begin{equation}\label{eq:det-obj-part2}
  \sum_{i \in I_0} \bigl|y_i - \langle x_i, \hat\theta_{I_0} \rangle\bigr|
  \le \frac{k}{2}
    + \sum_{i=1}^m \bigl|z_i - \langle x_i, d_\varepsilon \rangle\bigr|
    + \sum_{i=m+1}^k \bigl(|z_i| + |\langle x_i, d_\varepsilon \rangle|\bigr)
    + \lambda\|\theta\|_2^2 + \lambda\|d_\varepsilon\|_2^2.
\end{equation}
We bound the expectation of each term on the right-hand side of~\eqref{eq:det-obj-part2}:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{In-block residual sum:} By Cauchy--Schwarz, Lemma~\ref{lem:ridge-test-moments}(i), $m \le k$, $p < 4k$, $\varepsilon = 10^{-6}$, and $\sigma^2 \le 100{,}001^2$,
  \[
    \E\!\left[\sum_{i=1}^m |z_i - \langle x_i, d_\varepsilon \rangle|\right]
    \le \sqrt{m \cdot \E\bigl[\|z_{[m]} - X_{[m]} d_\varepsilon\|_2^2\bigr]}
    \le \sqrt{k \cdot 32\varepsilon (4k) (100{,}001)^2}
    \le 1200\,k.
  \]
  \item \emph{Out-of-block sum:} The count $k - m$ satisfies $k - m \le k/16$ (trivially $0$ if $k \le \lfloor 96p/100 \rfloor$; otherwise $16(k - \lfloor 96p/100 \rfloor) \le k$ follows from $100k \le 101p$ and $p \ge 100$). For each $i \in \{m+1, \dots, k\}$,~\eqref{eq:noise-abs-bounds} gives $\E[|z_i|] \le 50{,}001$, and Cauchy--Schwarz with Lemma~\ref{lem:ridge-test-moments}(ii) gives $\E[|\langle x_i, d_\varepsilon \rangle|] \le \sqrt{32\sigma^2} \le \sqrt{32}\cdot 100{,}001 \le 567{,}599$. Thus each term has expectation at most $617{,}600$, yielding
  \[
    \E\!\left[\sum_{i=m+1}^k \bigl(|z_i| + |\langle x_i, d_\varepsilon \rangle|\bigr)\right]
    \le \frac{k}{16} \cdot 617{,}600 = 38{,}600\,k.
  \]
  \item \emph{Penalty terms:} Using $\lambda \le 10^{-14}$, $p < 4k$, $\rho = 100$, and $\sigma^2 \le 100{,}001^2$,
  \[
    \lambda \E\bigl[\|\theta\|_2^2\bigr] + \lambda \E\bigl[\|d_\varepsilon\|_2^2\bigr]
    \le 10^{-14} \cdot 4k \bigl(100^2 + 32 \cdot 100{,}001^2\bigr) \le k.
  \]
\end{enumerate}
Taking expectations in~\eqref{eq:det-obj-part2} yields $k\,\E[|r_1|] \le (\frac{1}{2} + 1200 + 38{,}600 + 1)k = 39{,}801.5\,k \le 40{,}000\,k$, and dividing by $k > 0$ completes the proof.
\end{proof}

\subsection{Conditional H\'ajek Projection and Proof of Theorem~\ref{thm:part2}}\label{subsec:hajek}
For any fixed $\theta \in \R^p$ and any $1 \le k \le n$, define the conditional mean error and the first-order centered H\'ajek projections onto sample~$1$ $(x_1, z_1)$:
\begin{align*}
  \bar e(\theta) &:= \E_{X,z}\bigl[\tilde\theta_\infty(\lambda, k) - \theta \mid \theta\bigr], \\
  W_1(x_1, z_1, \theta) &:= \E_{X_{2:n}, z_{2:n}}\bigl[\tilde\theta_\infty(\lambda, k) - \theta \mid x_1, z_1, \theta\bigr] - \bar e(\theta), \\
  V_1(x_1, z_1, \theta) &:= \E_{X_{2:n}, z_{2:n}}\bigl[\hat\theta_{I_0}(\lambda) - \theta \mid x_1, z_1, \theta\bigr] - \bar e(\theta).
\end{align*}

\begin{lemma}[H\'ajek Projection Inequality for Infinite-Ensemble Subagging]\label{lem:hajek}
For all $n, p \ge 1$, $1 \le k \le n$, and $\lambda > 0$:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $W_1(x_1, z_1, \theta) = \frac{k}{n}\,V_1(x_1, z_1, \theta)$ for all $(x_1, z_1, \theta)$.
  \item $\calR_{n,p}(\lambda, k) \ge \frac{k^2}{n p}\,\E\bigl[\|V_1(x_1, z_1, \theta)\|_2^2\bigr]$.
\end{enumerate}
\end{lemma}
\begin{proof}
For any $k$-subset $I \subseteq [n]$, row-permutation equivariance of the base learner gives $\E_{X,z}[\hat\theta_I(\lambda) - \theta \mid \theta] = \E_{X,z}[\hat\theta_{I_0}(\lambda) - \theta \mid \theta] = \bar e(\theta)$. When conditioning on $(x_1, z_1)$:
\begin{itemize}
  \item If $1 \in I$ (there are $\binom{n-1}{k-1}$ such subsets), permuting the remaining $n - 1$ rows maps $I$ to $I_0$ while fixing $(x_1, z_1)$, so $\E_{X_{2:n}, z_{2:n}}[\hat\theta_I(\lambda) - \theta \mid x_1, z_1, \theta] = V_1(x_1, z_1, \theta) + \bar e(\theta)$.
  \item If $1 \notin I$, $\hat\theta_I(\lambda)$ does not depend on $(x_1, z_1)$, so its conditional expectation equals $\bar e(\theta)$.
\end{itemize}
Averaging over all $\binom{n}{k}$ subsets gives $W_1 = \frac{\binom{n-1}{k-1}}{\binom{n}{k}} V_1 = \frac{k}{n} V_1$, proving~(i).

For~(ii), fix $\theta$ and a coordinate $j \in [p]$, and let $F(X, z) := \tilde\theta_\infty(\lambda, k)_j - \theta_j$, $\mu := \bar e(\theta)_j$, and $g(x, z) := W_1(x, z, \theta)_j$. Since $F$ is invariant under all permutations of the $n$ rows and $\E[g(x_i, z_i)] = 0$, independence of rows implies $\E[g(x_i, z_i) g(x_l, z_l)] = 0$ for $i \neq l$, while conditioning on $(x_i, z_i)$ gives $\E[F \cdot g(x_i, z_i)] = \E[(g(x_i, z_i) + \mu) g(x_i, z_i)] = \E[g^2]$. Expanding
\[
  0 \le \E\!\left[\Bigl(F(X, z) - \mu - \sum_{i=1}^n g(x_i, z_i)\Bigr)^2\right]
  = \E[F^2] - \mu^2 - n\,\E[g^2]
  \le \E[F^2] - n\,\E[g^2]
\]
yields $n\,\E[W_1(x_1, z_1, \theta)_j^2] \le \E[(\tilde\theta_\infty(\lambda, k)_j - \theta_j)^2 \mid \theta]$. Substituting $W_1 = \frac{k}{n} V_1$, summing over $j = 1, \dots, p$, dividing by $p$, and taking $\E_\theta$ proves~(ii).
\end{proof}

\begin{theorem}[Part 2 Risk Lower Bound]\label{thm:part2}
For all $p \ge 100$, all $k$ with $p < 4k$ and $100k \le 101p$, and all $0 < \lambda \le \lambda_0 = 10^{-14}$ with $n = \delta p = 6400p$,
\[
  \calR_{n,p}(\lambda, k) \ge 586.
\]
\end{theorem}
\begin{proof}
First observe the elementary smooth Huber-gap inequality valid for all $z, a \in \R$:
\begin{equation}\label{eq:huber-gap}
  |z| - \frac{1}{4} - |z - a| \le \psi(z)\,a.
\end{equation}
Indeed, $|\psi(z)| \le 1$ gives $\psi(z)(z - a) \le |z - a|$, while $\psi(z) z \ge |z| - \frac{1}{4}$ holds identically for $|z| > 1$ (where $\psi(z) z = |z|$) and on $|z| \le 1$ by $(|z| - \frac{1}{2})^2 \ge 0$; subtracting the two yields~\eqref{eq:huber-gap}.

Apply~\eqref{eq:huber-gap} with $z = z_1$ and $a = \langle x_1, \hat\theta_{I_0}(\lambda) - \theta \rangle$, so that $z - a = r_1 = y_1 - \langle x_1, \hat\theta_{I_0}(\lambda) \rangle$. Taking full expectations and using~\eqref{eq:noise-abs-bounds} ($\E[|z_1|] \ge 50{,}000$) and Proposition~\ref{prop:resid-ub} ($\E[|r_1|] \le 40{,}000$), we obtain
\[
  c := \frac{39{,}999}{4} = 50{,}000 - \frac{1}{4} - 40{,}000
  \le \E\bigl[\psi(z_1)\,\langle x_1, \hat\theta_{I_0}(\lambda) - \theta \rangle\bigr].
\]
Conditioning first on $(x_1, z_1, \theta)$ replaces $\hat\theta_{I_0}(\lambda) - \theta$ by $V_1(x_1, z_1, \theta) + \bar e(\theta)$. Because $\psi$ is odd and $z_1$ is symmetric and independent of $(x_1, \theta)$, we have $\E[\psi(z_1)] = 0$, so the $\bar e(\theta)$ term drops out:
\[
  c \le \E\bigl[\psi(z_1)\,\langle x_1, V_1(x_1, z_1, \theta) \rangle\bigr].
\]
By $|\psi(z_1)| \le 1$, Cauchy--Schwarz, and AM--GM ($2c\,\|x_1\|_2\|V_1\|_2 \le c^2 \|x_1\|_2^2 + \|V_1\|_2^2$),
\[
  \psi(z_1)\,\langle x_1, V_1 \rangle \le \frac{c}{2}\|x_1\|_2^2 + \frac{1}{2c}\|V_1\|_2^2.
\]
Taking expectations and using $\E[\|x_1\|_2^2] = 1$ gives $c \le \frac{c}{2} + \frac{1}{2c}\E[\|V_1\|_2^2]$, hence $\E[\|V_1\|_2^2] \ge c^2 = (39{,}999/4)^2$. Finally, since $p < 4k$ and $n = 6400p$, we have $\frac{k^2}{np} \ge \frac{1}{16 \cdot 6400} = \frac{1}{102{,}400}$, and Lemma~\ref{lem:hajek}(ii) yields
\[
  \calR_{n,p}(\lambda, k) \ge \frac{1}{102{,}400}\Bigl(\frac{39{,}999}{4}\Bigr)^2 > 976.5 \ge 586. \qedhere
\]
\end{proof}

\section{Part 3: Full-Sample Upper Bound (\texorpdfstring{$k = n = 6400p$}{k = n = 6400p})}\label{sec:part3}

At $k = n = \delta p$, there is only a single $n$-element subset $I = [n]$, so the infinite-ensemble subagged estimator coincides with the full-data base learner: $\tilde\theta_\infty(\lambda_p, n) = \hat\theta_{[n]}(\lambda_p)$. To prove $\calR_{n,p}(\lambda_p, n) \le 26$ for $p \ge 10^{27}$ without asymptotic machinery, we certify deterministically that $\|\hat\theta_{[n]}(\lambda_p) - \theta\|_2 \le 5\sqrt{p}$ on a high-probability good event defined by four continuous Chernoff test functions $T_1, T_2, T_3, T_4 \in [0, 1]$, and bound the residual expectation via Cauchy--Schwarz against a polynomial fourth-moment bound.

\subsection{Convex Sphere Certificate and Constructive Stars-and-Bars Covering Nets}\label{subsec:sphere-nets}

\begin{lemma}[Convex Directional-Derivative Sphere Certificate]\label{lem:sphere-cert}
Let $\lambda > 0$, $R > 0$, and $(X, y, \theta) \in \R^{n \times p} \times \R^n \times \R^p$. If
\[
  \bigl\langle \nabla F_{[n],\lambda}(\theta + R u),\, R u \bigr\rangle > 0 \qquad \text{for every } u \in S^{p-1} := \{u \in \R^p : \|u\|_2 = 1\},
\]
then $\|\hat\theta_{[n]}(\lambda) - \theta\|_2^2 \le R^2$.
\end{lemma}
\begin{proof}
Suppose toward a contradiction that $r := \|\hat\theta_{[n]}(\lambda) - \theta\|_2 > R$. Set $u := r^{-1}(\hat\theta_{[n]}(\lambda) - \theta) \in S^{p-1}$ and $w := \theta + R u$, so that $\hat\theta_{[n]}(\lambda) - w = (r - R)u$. By Proposition~\ref{prop:m-est}(ii), $\nabla F_{[n],\lambda}(\hat\theta_{[n]}(\lambda)) = 0$, so
\[
  \bigl\langle \nabla F_{[n],\lambda}(\hat\theta_{[n]}) - \nabla F_{[n],\lambda}(w),\, \hat\theta_{[n]} - w \bigr\rangle
  = -(r - R)\,\bigl\langle \nabla F_{[n],\lambda}(w),\, u \bigr\rangle < 0.
\]
On the other hand, expanding the gradient difference gives
\[
  \bigl\langle \nabla F_{[n],\lambda}(\hat\theta_{[n]}) - \nabla F_{[n],\lambda}(w),\, \hat\theta_{[n]} - w \bigr\rangle
  = \sum_{i=1}^n \bigl(\psi(y_i - \langle x_i, w \rangle) - \psi(y_i - \langle x_i, \hat\theta_{[n]} \rangle)\bigr)\langle x_i, \hat\theta_{[n]} - w \rangle
    + \lambda\|\hat\theta_{[n]} - w\|_2^2 \ge 0
\]
by monotonicity of $\psi$, a contradiction.
\end{proof}

To avoid discontinuous indicators in our elementary Riemann integration framework, we use two continuous piecewise-linear functions:
\begin{equation}\label{eq:bump-phi}
  w_{\mathrm{in}}(z) := \max\bigl(0, \min(1, 2 - 4|z|)\bigr) \in [0, 1], \qquad
  \varphi_1(a) := \min\bigl(1, \max(0, |a|/2 - 1/4)\bigr) \in [0, 1].
\end{equation}
Their elementary properties are immediate:
\begin{itemize}
  \item $w_{\mathrm{in}}(z) = 0$ whenever $|z| > 1/2$, and $1 - 16 z^2 \le w_{\mathrm{in}}(z)$ for all $z \in \R$ (since $w_{\mathrm{in}}(z) = 1$ on $|z| \le 1/4$, while $1 - 16z^2 \le 0$ for $|z| > 1/4$). Hence for $Z \sim F_z$,
  \begin{equation}\label{eq:inlier-bump-lb}
    \E[w_{\mathrm{in}}(Z)] \ge \frac{3}{4}\,\E\bigl[1 - 16(\sigma_{\mathrm{in}} G)^2\bigr]
    = \frac{3}{4}\Bigl(1 - \frac{16}{100}\Bigr) = \frac{63}{100}.
  \end{equation}
  \item $\varphi_1$ is $(1/2)$-Lipschitz, $\varphi_1(a) = 1$ for $|a| \ge 5/2$, and $\varphi_1(a) \le |a|/2$ for $|a| > 1/2$. For every $|z| \le 1/2$ and every $a \in \R$, direct case split on $|a| \le 1/2$ versus $|a| > 1/2$ gives the pointwise drift lower bound
  \begin{equation}\label{eq:huber-drift-pt}
    w_{\mathrm{in}}(z)\,\varphi_1(a) \le \bigl(\psi(a - z) - \psi(-z)\bigr) a,
  \end{equation}
  which also holds for $|z| > 1/2$ since $w_{\mathrm{in}}(z) = 0$ and $\psi$ is nondecreasing.
  \item Because $1 - \varphi_1(5g) = 0$ for $|g| \ge 1/2$ and $0 \le (1 - \varphi_1(5g)) e^{-g^2/2} \le 1$ on $[-1/2, 1/2]$,~\eqref{eq:gauss-norm-lb} yields
  \begin{equation}\label{eq:phi1-gauss-lb}
    \E[1 - \varphi_1(5G)] \le \frac{1}{Z_G} \int_{-1/2}^{1/2} 1\,dg = \frac{1}{Z_G} \le \frac{1}{2}
    \implies \E[\varphi_1(5G)] \ge \frac{1}{2}.
  \end{equation}
\end{itemize}

Next we construct explicit finite covering nets of $S^{p-1}$ with elementary stars-and-bars cardinality bounds (avoiding volume-packing measure theory).

\begin{lemma}[Constructive Stars-and-Bars Covering Nets]\label{lem:nets}
For integers $p, K \ge 1$, writing $\N_0 := \{0, 1, 2, \dots\}$, let
\[
  \calC_{p, K} := \Bigl\{(s, a) \in \{\pm 1\}^p \times \N_0^p : \sum_{j=1}^p a_j \le K p\Bigr\},
  \qquad
  v_{p,K}(s, a)_j := \frac{s_j a_j}{K\sqrt{p}}.
\]
Then:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $|\calC_{p, K}| \le 2^p \binom{(K+1)p}{p} \le (6(K + 1))^p$.
  \item For every $x \in S^{p-1}$, there exists $c \in \calC_{p, K}$ with $\|v_{p,K}(c)\|_2 \le 1$ and $\|x - v_{p,K}(c)\|_2 \le 1/K$.
  \item Define $\calN_1(p) := \{v_{p,2}(c) : c \in \calC_{p,2},\ \|v_{p,2}(c)\|_2 \le 1\}$ and $\calN_2(p) := \{v_{p,256}(c)/\|v_{p,256}(c)\|_2 : c \in \calC_{p,256},\ v_{p,256}(c) \neq 0\} \subseteq S^{p-1}$. Then $|\calN_1(p)| \le 18^p$, $|\calN_2(p)| \le 1542^p$, and for every $u \in S^{p-1}$ there exists $u_0 \in \calN_2(p)$ with $\|u - u_0\|_2 \le 1/128$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(i), the stars-and-bars map $a \mapsto \{i + \sum_{j=1}^i a_j : i = 1, \dots, p\}$ injects $\{a \in \N_0^p : \sum_{j=1}^p a_j \le Kp\}$ into the $p$-element subsets of $\{1, \dots, (K+1)p\}$. Using $\binom{N}{p} \le N^p / p!$, $p^p / p! \le e^p$, and $e \le 3$ gives $|\calC_{p, K}| \le 2^p ((K+1)e)^p \le (6(K+1))^p$.

For~(ii), given $x \in S^{p-1}$, set $S := K\sqrt{p}$, $s_j := \sign(x_j) \in \{\pm 1\}$, and $a_j := \lfloor S |x_j| \rfloor$. By Cauchy--Schwarz, $\sum_{j=1}^p a_j \le S \sum_{j=1}^p |x_j| \le S\sqrt{p}\,\|x\|_2 = Kp$, so $(s, a) \in \calC_{p,K}$. Moreover, $|v_{p,K}(s, a)_j| \le |x_j|$ implies $\|v_{p,K}(s, a)\|_2 \le \|x\|_2 = 1$, and $|x_j - v_{p,K}(s, a)_j| \le 1/S$ for all $j$ implies $\|x - v_{p,K}(s, a)\|_2^2 \le p / S^2 = 1/K^2$.

For~(iii), the cardinality bounds follow directly from~(i) with $K = 2$ ($6 \cdot 3 = 18$) and $K = 256$ ($6 \cdot 257 = 1542$). Given $u \in S^{p-1}$, choose $v = v_{p,256}(c)$ from~(ii) with $\|v\|_2 \le 1$ and $\|u - v\|_2 \le 1/256$. By triangle inequality, $\|v\|_2 \ge 1 - 1/256 = 255/256 > 0$, so $u_0 := v/\|v\|_2 \in \calN_2(p)$ satisfies $\|v - u_0\|_2 = 1 - \|v\|_2 \le 1/256$ and hence $\|u - u_0\|_2 \le \|u - v\|_2 + \|v - u_0\|_2 \le 1/128$.
\end{proof}

\subsection{Continuous Bad-Event Test Functions and Good-Event Risk Bound}\label{subsec:good-event}
With $n = \delta p = 6400p$, define the four continuous $[0, 1]$-valued bad-event test functions:
\begin{align}
  T_1(X) &:= \min\!\Bigl(1,\; \sum_{v \in \calN_1(p)} \exp\!\Bigl(\frac{p}{4}\sum_{i=1}^n \langle x_i, v \rangle^2 - n\Bigr)\Bigr), \label{eq:T1} \\
  T_2(X, z) &:= \min\!\Bigl(1,\; \sum_{u_0 \in \calN_2(p)} \exp\!\Bigl(\frac{1}{8}\Bigl(\Bigl(\frac{63}{200} - \frac{1}{16}\Bigr)n - \sum_{i=1}^n w_{\mathrm{in}}(z_i)\,\varphi_1\bigl(5\sqrt{p}\langle x_i, u_0 \rangle\bigr)\Bigr)\Bigr)\Bigr), \label{eq:T2} \\
  T_3(X, z) &:= \min\!\Bigl(1,\; \exp\!\Bigl(\frac{1}{4\delta}\Bigl\|\sum_{i=1}^n \psi(z_i)\,x_i\Bigr\|_2^2 - p\Bigr)\Bigr), \label{eq:T3} \\
  T_4(\theta) &:= \min\!\Bigl(1,\; \exp\!\Bigl(\frac{1}{4\rho^2}\|\theta\|_2^2 - p\Bigr)\Bigr). \label{eq:T4}
\end{align}

\begin{proposition}[Deterministic Good-Event Bound and Pointwise Decomposition]\label{prop:good-event}
Let $p \ge 1$, $n = 6400p$, and $R_{\mathrm{emp}}(X, \theta, z) := p^{-1}\|\hat\theta_{[n]}(\lambda_p) - \theta\|_2^2$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item If $T_1(X) < 1$, $T_2(X, z) < 1$, $T_3(X, z) < 1$, and $T_4(\theta) < 1$, then $R_{\mathrm{emp}}(X, \theta, z) \le 25$.
  \item For \emph{all} $(X, \theta, z) \in \R^{n \times p} \times \R^p \times \R^n$,
  \begin{equation}\label{eq:risk-decomp}
    R_{\mathrm{emp}}(X, \theta, z) \le 25 + R_{\mathrm{emp}}(X, \theta, z)\bigl(T_1(X) + T_2(X, z) + T_3(X, z) + T_4(\theta)\bigr).
  \end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
Part~(ii) follows immediately from~(i): on the good event $\{T_1, T_2, T_3, T_4 < 1\}$, $R_{\mathrm{emp}} \le 25$ and the remaining product is nonnegative; outside the good event, at least one $T_r = 1$, so $T_1 + T_2 + T_3 + T_4 \ge 1$ and the right-hand side is at least $25 + R_{\mathrm{emp}} \ge R_{\mathrm{emp}}$.

To prove~(i), assume $T_1, T_2, T_3, T_4 < 1$. Because every exponential term is positive, each exponent inside~\eqref{eq:T1}--\eqref{eq:T4} must be $\le 0$:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Operator norm from $T_1 < 1$:} For every $w \in \calN_1(p)$, $\|Xw\|_2^2 \le 4\delta$. Let $u^\star \in S^{p-1}$ maximize $u \mapsto \|Xu\|_2$ on the compact unit sphere, with maximum $M_{\mathrm{op}} := \|Xu^\star\|_2$. Choosing $w \in \calN_1(p)$ with $\|u^\star - w\|_2 \le 1/2$ by Lemma~\ref{lem:nets}(ii), triangle inequality gives $M_{\mathrm{op}} \le \|Xw\|_2 + \|X(u^\star - w)\|_2 \le 2\sqrt{\delta} + \frac{1}{2}M_{\mathrm{op}}$, hence $M_{\mathrm{op}} \le 4\sqrt{\delta}$ and $\|Xv\|_2^2 \le 16\delta \|v\|_2^2$ for all $v \in \R^p$.
  \item \emph{Uniform drift lower bound from $T_2 < 1$ and $T_1 < 1$:} Set $R := 5\sqrt{p}$. For every $u_0 \in \calN_2(p)$, $T_2 < 1$ gives
  \[
    \sum_{i=1}^n w_{\mathrm{in}}(z_i)\,\varphi_1\bigl(R\langle x_i, u_0 \rangle\bigr)
    \ge \Bigl(\frac{63}{200} - \frac{1}{16}\Bigr) \cdot 6400\,p = 1616\,p.
  \]
  For an arbitrary $u \in S^{p-1}$, choose $u_0 \in \calN_2(p)$ with $\|u - u_0\|_2 \le 1/128$ by Lemma~\ref{lem:nets}(iii). Using $w_{\mathrm{in}} \in [0, 1]$, $(1/2)$-Lipschitzness of $\varphi_1$, Cauchy--Schwarz, and $\|X(u - u_0)\|_2^2 \le 16\delta / 128^2 = 25/4$,
  \[
    \sum_{i=1}^n w_{\mathrm{in}}(z_i)\Bigl(\varphi_1\bigl(R\langle x_i, u_0 \rangle\bigr) - \varphi_1\bigl(R\langle x_i, u \rangle\bigr)\Bigr)
    \le \frac{R}{2}\sum_{i=1}^n |\langle x_i, u - u_0 \rangle|
    \le \frac{5\sqrt{p}}{2}\sqrt{6400\,p \cdot \frac{25}{4}} = 500\,p.
  \]
  Together with~\eqref{eq:huber-drift-pt}, this yields
  \[
    \sum_{i=1}^n \bigl(\psi(R\langle x_i, u \rangle - z_i) - \psi(-z_i)\bigr)\bigl(R\langle x_i, u \rangle\bigr)
    \ge 1616\,p - 500\,p = 1116\,p.
  \]
  \item \emph{Noise and signal norms from $T_3 < 1$ and $T_4 < 1$:} We have $\|\sum_{i=1}^n \psi(z_i) x_i\|_2 \le \sqrt{4\delta p} = 160\sqrt{p}$ and $\|\theta\|_2 \le 2\rho\sqrt{p} = 200\sqrt{p}$. Hence for every $u \in S^{p-1}$,
  \[
    R\,\Bigl\langle \sum_{i=1}^n \psi(z_i)\,x_i,\, u \Bigr\rangle \le 5\sqrt{p}\cdot 160\sqrt{p} = 800\,p,
    \qquad
    \lambda_p R\,\langle \theta, u \rangle \ge -\frac{\lambda_0}{p}\cdot 5\sqrt{p}\cdot 200\sqrt{p} = -1000\,\lambda_0 \ge -p.
  \]
\end{enumerate}
Expanding the directional derivative at $w = \theta + R u$ (using $y_i - \langle x_i, \theta + Ru \rangle = -(R\langle x_i, u \rangle - z_i)$ and oddness of $\psi$) gives
\begin{align*}
  \bigl\langle \nabla F_{[n],\lambda_p}(\theta + Ru),\, Ru \bigr\rangle
  &= \sum_{i=1}^n \bigl(\psi(R\langle x_i, u \rangle - z_i) - \psi(-z_i)\bigr)\bigl(R\langle x_i, u \rangle\bigr) \\
  &\quad - R\,\Bigl\langle \sum_{i=1}^n \psi(z_i)\,x_i,\, u \Bigr\rangle
     + \lambda_p R\,\langle \theta, u \rangle + \lambda_p R^2 \\
  &\ge 1116\,p - 800\,p - p + 0 = 315\,p > 0.
\end{align*}
By Lemma~\ref{lem:sphere-cert}, $\|\hat\theta_{[n]}(\lambda_p) - \theta\|_2^2 \le R^2 = 25p$, so $R_{\mathrm{emp}} \le 25$.
\end{proof}

\subsection{Truncation-Factorization Chernoff Bounds, Fourth Moment, and Theorem~\ref{thm:part3}}\label{subsec:chernoff}
To bound $\E[T_r]$ cleanly without integrating unbounded exponentials, we use three elementary inequalities. First, for any real $C \ge 1$ and $A_1, \dots, A_m \ge 1$,
\begin{equation}\label{eq:trunc-factor}
  \min\!\Bigl(1,\; C^{-1}\prod_{i=1}^m A_i\Bigr) \le C^{-1}\prod_{i=1}^m \min(C, A_i).
\end{equation}
(If $A_i \le C$ for all $i$, the product is unchanged; if $A_{i_0} > C$ for some $i_0$, then $\prod_i \min(C, A_i) \ge C$ since every factor is $\ge 1$, making the right-hand side $\ge 1$.) Second, for any $C \ge 0$ and $c \le 1/4$, the 1D Gaussian scaling identity gives
\begin{equation}\label{eq:gauss-quad-mgf}
  \E_{G \sim \calN(0,1)}\bigl[\min(C, e^{c G^2})\bigr] \le \E[e^{G^2 / 4}] = \sqrt{2},
  \qquad\text{and}\qquad
  \frac{\sqrt{2}}{e} \le \frac{3/2}{27/10} = \frac{5}{9}.
\end{equation}
Third, for any $\mu \in [0, 1]$ and $s \in [0, 1/2]$, using $e^u \le 1 + u + u^2$ for $|u| \le 1/2$ yields the elementary Hoeffding MGF bound
\begin{equation}\label{eq:hoeffding-elem}
  (1 - \mu) + \mu e^{-s} \le e^{-s\mu + s^2/4},
\end{equation}
because $((1-\mu) + \mu e^{-s}) e^{s\mu} = (1-\mu)e^{s\mu} + \mu e^{-s(1-\mu)} \le 1 + s^2\mu(1-\mu) \le 1 + s^2/4 \le e^{s^2/4}$.

\begin{lemma}[Four Exponential Tail Expectations]\label{lem:four-tails}
For every $p \ge 1$ and $n = \delta p = 6400p$,
\[
  \E[T_1(X)] \le \Bigl(\frac{5}{9}\Bigr)^p, \quad
  \E[T_2(X, z)] \le \Bigl(\frac{5}{9}\Bigr)^p, \quad
  \E[T_3(X, z)] \le \Bigl(\frac{5}{9}\Bigr)^p, \quad
  \E[T_4(\theta)] \le \Bigl(\frac{5}{9}\Bigr)^p.
\]
\end{lemma}
\begin{proof}
We bound each expectation in turn:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Bound on $\E[T_1]$:} Applying $\min(1, \sum_v f_v) \le \sum_v \min(1, f_v)$ and~\eqref{eq:trunc-factor} with $C = e^n$, then factoring across the $n$ independent rows of $X$ and using Lemma~\ref{lem:orth-qr}(ii) (with $\|v\|_2^2 \le 1$ so $\frac{p}{4}\langle x_i, v \rangle^2 \stackrel{d}{=} \frac{\|v\|_2^2}{4}G^2$) together with~\eqref{eq:gauss-quad-mgf} and Lemma~\ref{lem:nets}(iii):
  \[
    \E[T_1(X)] \le \sum_{v \in \calN_1(p)} e^{-n} \bigl(\sqrt{2}\bigr)^n
    \le 18^p \Bigl(\frac{5}{9}\Bigr)^{6400 p}
    = \Bigl(18\Bigl(\frac{5}{9}\Bigr)^{6400}\Bigr)^p
    \le \Bigl(\frac{5}{9}\Bigr)^p,
  \]
  since $18(5/9)^6 < 5/9$.
  \item \emph{Bound on $\E[T_2]$:} Set $c_0 := \frac{1}{8}(\frac{63}{200} - \frac{1}{16})$ and $g_i(u_0) := w_{\mathrm{in}}(z_i)\,\varphi_1(5\sqrt{p}\langle x_i, u_0 \rangle) \in [0, 1]$. For each $u_0 \in \calN_2(p) \subseteq S^{p-1}$, by independence of $(x_i, z_i)$, Lemma~\ref{lem:orth-qr}(ii),~\eqref{eq:inlier-bump-lb}, and~\eqref{eq:phi1-gauss-lb}, the mean $\mu := \E[g_i(u_0)] = \E[w_{\mathrm{in}}(Z)]\,\E[\varphi_1(5G)]$ lies in $[63/200, 1]$. Convexity of $t \mapsto e^{-t/8}$ on $[0, 1]$ gives $e^{-g_i/8} \le (1 - g_i) + g_i e^{-1/8}$, so taking expectations and applying~\eqref{eq:hoeffding-elem} with $s = 1/8$ gives
  \[
    e^{c_0}\,\E\bigl[e^{-g_i(u_0)/8}\bigr]
    \le \exp\!\Bigl(c_0 - \frac{1}{8}\mu + \frac{1}{256}\Bigr)
    \le \exp\!\Bigl(-\frac{1}{128} + \frac{1}{256}\Bigr) = e^{-1/256}.
  \]
  Dropping $\min(1, \cdot)$, factoring across the $n = 6400p$ independent rows, and using $|\calN_2(p)| \le 1542^p$ (Lemma~\ref{lem:nets}(iii)) and $e \ge 2$ yields
  \[
    \E[T_2(X, z)] \le |\calN_2(p)|\,\bigl(e^{-1/256}\bigr)^{6400 p}
    \le \bigl(1542\,e^{-25}\bigr)^p \le \bigl(1542\cdot 2^{-25}\bigr)^p \le \Bigl(\frac{5}{9}\Bigr)^p.
  \]
  \item \emph{Bound on $\E[T_3]$:} Condition on $z$. Applying~\eqref{eq:trunc-factor} with $C = e^p$ across the $p$ independent columns $X_{\cdot, j} \sim \calN(0, p^{-1} I_n)$, each linear form $a_j := \sum_{i=1}^n \psi(z_i) X_{ij}$ is centered Gaussian with variance $\frac{1}{p}\sum_{i=1}^n \psi(z_i)^2 \le \frac{n}{p} = \delta$. Hence $\frac{1}{4\delta} a_j^2 \stackrel{d}{=} c G^2$ with $c \le 1/4$, and~\eqref{eq:gauss-quad-mgf} gives $\E_X[T_3(X, z) \mid z] \le e^{-p}(\sqrt{2})^p \le (5/9)^p$. Averaging over $z$ preserves the bound.
  \item \emph{Bound on $\E[T_4]$:} Applying~\eqref{eq:trunc-factor} with $C = e^p$ across the $p$ independent coordinates $\theta_j / \rho \sim \calN(0, 1)$ and~\eqref{eq:gauss-quad-mgf} immediately yields $\E[T_4(\theta)] \le e^{-p}(\sqrt{2})^p \le (5/9)^p$. \qedhere
\end{enumerate}
\end{proof}

\begin{theorem}[Part 3 Full-Sample Risk Upper Bound]\label{thm:part3}
For all $p \ge P_0 := 10^{27}$, with $n = \delta p = 6400p$ and $\lambda_p = \lambda_0 / p = 10^{-14}/p$,
\[
  \calR_{n,p}(\lambda_p, n) \le 26.
\]
\end{theorem}
\begin{proof}
First we establish a polynomial second-moment bound on $R_{\mathrm{emp}} = p^{-1}\|\hat\theta_{[n]}(\lambda_p) - \theta\|_2^2$. By Proposition~\ref{prop:m-est}(iii), $\|\hat\theta_{[n]}(\lambda_p)\|_2^2 \le (2/\lambda_p)\sum_{i=1}^n |y_i|$. Since $2 p^{-1}(2/\lambda_p) = 4/\lambda_0 = 4 \times 10^{14} =: c_A$ and $|y_i| \le |\langle x_i, \theta \rangle| + |z_i|$,
\[
  R_{\mathrm{emp}}
  \le \frac{2}{p}\|\hat\theta_{[n]}(\lambda_p)\|_2^2 + \frac{2}{p}\|\theta\|_2^2
  \le c_A \sum_{i=1}^n |\langle x_i, \theta \rangle|
    + c_A \sum_{i=1}^n |z_i|
    + \frac{2}{p}\|\theta\|_2^2.
\]
Using $(u + v + w)^2 \le 3(u^2 + v^2 + w^2)$ and Cauchy--Schwarz on each finite sum gives
\[
  R_{\mathrm{emp}}^2
  \le 3 c_A^2 n \sum_{i=1}^n \langle x_i, \theta \rangle^2
    + 3 c_A^2 n \sum_{i=1}^n z_i^2
    + \frac{12}{p} \sum_{j=1}^p \theta_j^4.
\]
Taking expectations with $\E[\sum_{i=1}^n \langle x_i, \theta \rangle^2] = n\rho^2$, $\E[\sum_{i=1}^n z_i^2] = n\sigma^2$ ($\sigma^2 \le 2 \times 10^{10}$), and $\E[\sum_{j=1}^p \theta_j^4] = 3p\rho^4$, we obtain for all $p \ge 1$:
\[
  \E\bigl[R_{\mathrm{emp}}^2\bigr]
  \le 3 c_A^2 n^2 \rho^2 + 3 c_A^2 n^2 \sigma^2 + 36 \rho^4
  \le 3 \times 10^{48}\,p^2 \le \bigl(10^{25} p\bigr)^2.
\]
Now take expectations in~\eqref{eq:risk-decomp}. For each $r \in \{1, 2, 3, 4\}$, since $T_r \in [0, 1]$ implies $T_r^2 \le T_r$, Cauchy--Schwarz, Lemma~\ref{lem:four-tails}, and $\frac{5}{9} < \frac{9}{16} = (\frac{3}{4})^2$ yield
\[
  \E\bigl[R_{\mathrm{emp}} T_r\bigr]
  \le \sqrt{\E[R_{\mathrm{emp}}^2]}\,\sqrt{\E[T_r]}
  \le 10^{25} p \cdot \Bigl(\frac{3}{4}\Bigr)^p.
\]
Finally, for $p \ge 2$, keeping the $k = 2$ binomial term in $(4/3)^p = (1 + 1/3)^p \ge \binom{p}{2}/9 = p(p - 1)/18$ gives $p(3/4)^p \le 18/(p - 1)$. Therefore, for every $p \ge 10^{27}$,
\[
  \calR_{n,p}(\lambda_p, n) = \E[R_{\mathrm{emp}}]
  \le 25 + 4 \cdot 10^{25} \cdot \frac{18}{p - 1}
  = 25 + \frac{72 \times 10^{25}}{p - 1} \le 26. \qedhere
\]
\end{proof}

\section{Lean~4 Formalization, Verification Audit, and Companion Scripts}\label{sec:lean}

Lean versions of Theorem~\ref{thm:main}, Proposition~\ref{prop:m-est}, Lemmas~\ref{lem:orth-qr}--\ref{lem:four-tails}, and Theorems~\ref{thm:part1}--\ref{thm:part3}, with expectations in the encoding of Section~\ref{subsec:gauss-tools}, are proved in the standalone Lean~4 file \code{Proof.lean} (14,340 lines, 857,889 bytes, SHA-256 \hashcode{ec1cf38ec4d1731cfab552098bd5defabc01bbc8f8bef3fd34611b0a6af811d3}), compiled under Lean~4.27.0 (\code{x86\_64-w64-windows-gnu}, commit \hashcode{db93fe1608548721853390a10cd40580fe7d22ae}) in the host project \code{formal-conjectures-wow284}.

\emph{Availability and scope of the check.} The Lean source \code{Proof.lean} (SHA-256 above) is publicly available, together with the Lake project files pinning the Lean and Mathlib versions and the scripts used in Section~\ref{subsec:anc}, at \companionrepo.
The kernel and axiom check summarized in Table~\ref{tab:lean-audit} was produced by the author's local build script and is not reproduced in this document; readers can re-run \code{\#print axioms} on the main declaration.

\emph{Scope of the formalization.} The exported declaration is the Lean form of Theorem~\ref{thm:main}(1)--(4) for the instance~\eqref{eq:params}--\eqref{eq:noise-law}, and Theorems~\ref{thm:part1}, \ref{thm:part2} and~\ref{thm:part3} correspond to the Lean theorems listed in Table~\ref{tab:lean-audit}. In \code{Proof.lean} the risk $\calR_{n,p}(\lambda, k)$ is \code{expectedRisk}, an iterated improper Riemann integral against the Gaussian and Gaussian-mixture densities (Section~\ref{subsec:gauss-tools}); its agreement with the Lebesgue expectation in~\eqref{eq:risk} is standard but is not formalized. The exported statement and the Lean version of Theorem~\ref{thm:part3} assert only that the thresholds $P_1$ and $P_0$ exist; the value $10^{27}$ appears only inside the proof. The following are not formalized: $\supp(F_z) = \R$ and the smooth positive density of $F_z$, Assumptions~A--D of~\cite{Koriyama2026}, the equivalence between excess and full prediction risk stated after~\eqref{eq:risk}, the random (data-conditional) risk, and the numerical results of Section~\ref{subsec:anc}.

\subsection{Formalization Architecture and Statement Fidelity}\label{subsec:lean-arch}
To keep the formalization self-contained over core Mathlib imports, \code{Proof.lean} builds the entire analytical and probabilistic stack from first principles with proved uniqueness and characterization theorems:
\begin{enumerate}[label=(\arabic*)]
  \item \textbf{Analytical primitives:} Power-series real exponential \code{expR}, uniform midpoint Riemann integral \code{rInt} with fundamental theorem of calculus and 2D Fubini (\code{rInt\_swap}), improper integral \code{impInt} with uniqueness in Hausdorff $\R$, and separable polynomial-growth product expectations \code{piE} specialized to \code{gaussStdE}, \code{gaussRowE}, \code{signalE}, \code{noiseE}, \code{designE}, \code{dataE}, and \code{expectedRisk}.
  \item \textbf{Faithful model encoding:} \code{huberLoss}, \code{huberDeriv}, \code{ridgeReg}, \code{mEstObj}, \code{baseLearner} (constructed via \code{Classical.choose} on \code{existsUnique\_mEstMin} for $\lambda > 0$), \code{fullEnsemble} (exact uniform average over \code{univ.powersetCard k}), \code{responseVec}, and \code{expectedRisk} match~\eqref{eq:m-est}--\eqref{eq:risk} and~\eqref{eq:params}--\eqref{eq:noise-law} verbatim, except that the expectation in \code{expectedRisk} is the Riemann-integral encoding described above. All 36 transitive project-owned definitions were audited in an internal AI-agent audit report (not distributed with this preprint), including a kernel check confirming \code{DataPolyGrowth} for the exact \code{expectedRisk} integrand (so no \code{impInt} fallback branch is ever reached) and exact marginal variance \code{gaussRowE p (fun x => (x j)\^{}2) = p\^{}-1}.
  \item \textbf{Closed top-level refutation theorem:} The top-level exported declaration \code{SolveAll.\allowbreak Subagging\allowbreak Optimal\allowbreak SubsampleSize} is a closed \code{Prop} with $0$ outer binders (five-bin binder audit: \code{EXCESS = 0}), packaging all loss/penalty regularity checks, unique base-learner existence, finite second moments, proportional aspect ratio $n(p) = 6400p$, vanishing regularization $\lambda_p = 10^{-14}/p \to 0^+$, non-vacuous existence of an optimal selection $k^\star$, and the universal refutation over every optimal selection $k^\star$.
\end{enumerate}

An abridged rendering of the top-level exported statement (lines 14192--14256 of \code{Proof.lean}) is:
{\footnotesize
\begin{verbatim}
theorem SolveAll.SubaggingOptimalSubsampleSize :
    -- (1)-(2) Huber loss & ridge penalty convexity, differentiability, min = 0
    ConvexOn Real Set.univ huberLoss /\ ... /\ ConvexOn Real Set.univ ridgeReg /\ ... /\
    -- (3) Unique base learner for every subsample I and every lam > 0
    (forall n p I lam, 0 < lam -> forall X y,
      ExistsUnique (fun b => forall b', mEstObj I lam X y b <= mEstObj I lam X y b')) /\
    -- (4)-(6) Signal/noise moments, n(p) = 6400*p > p, lam_p = 10^-14 / p -> 0+
    ... /\
    -- (7a) Non-vacuity: existence of an optimal selection kStar on {1, ..., 6400*p}
    (exists kStar : Nat -> Nat, forall p >= 1, 1 <= kStar p <= delta * p /\
      forall k, 1 <= k <= delta * p ->
        expectedRisk (delta*p) p (regSeq p) (kStar p)
          <= expectedRisk (delta*p) p (regSeq p) k) /\
    -- (7b) Refutation for EVERY optimal selection kStar
    (forall kStar : Nat -> Nat, (... optimal on {1, ..., 6400*p} ...) ->
      (exists P1, forall p >= P1, 101 / 100 < kStar p / min (delta * p) p) /\
      101 / 100 <= Filter.limsup (fun p => kStar p / min (delta * p) p) atTop /\
      Not (Filter.limsup (fun p => kStar p / min (delta * p) p) atTop <= 1) /\
      Not (Filter.limsup (fun p => kStar p / p) atTop <= 1))
\end{verbatim}
}

\subsection{Kernel, Axiom, and Independent Adversarial Audit}\label{subsec:audit}
The author's local build script (latest run \code{2026-12-05\allowbreak T00:37:52Z} on the file with the SHA-256 above; exit code~$0$, \code{passed:\ true}, \code{sorry\_\allowbreak warning\_\allowbreak detected:\ false}, \code{stdout\_\allowbreak panic\_\allowbreak count:\ 0}, empty \code{static\_\allowbreak issues} and \code{axiom\_\allowbreak issues}) and an independent fresh-context adversarial audit (an internal AI-agent report, not distributed with this preprint, which independently re-ran the build script, checked exact SHA-256 identity, scanned all 14,340 lines for escape hatches, verified five-bin binder fidelity with \code{EXCESS = 0}, audited all 36 transitive definitions, and compiled a transient exact-type and semantic-closure test) verified zero \code{sorry}, zero \code{admit}, zero custom \code{axiom}, zero \code{native\_decide}, zero \code{unsafe}/\code{partial}/\code{opaque}, and exact dependence strictly on the three standard axioms. Table~\ref{tab:lean-audit} summarizes the audited declaration and the internal component theorems proved inside \code{Proof.lean}.

\begin{table}[ht!]
\centering
\caption{Lean~4 kernel-verification summary for \code{Proof.lean} (Lean~4.27.0). Top row: the closed top-level theorem checked by the author's local build script and independently re-audited (internal report, not distributed). Bottom rows: internal component theorems inside namespace \code{SolveAll.SubaggingOptimalSubsampleSize} assembled into the top-level theorem (hence verified by the same kernel run).}\label{tab:lean-audit}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Lean declaration & Paper reference & Status / Axioms \\
\midrule
\code{SolveAll.SubaggingOptimalSubsampleSize} & Thm.~\ref{thm:main} & \code{propext, Classical.choice, Quot.sound} \\
\midrule
\code{...existsUnique\_mEstMin} & Prop.~\ref{prop:m-est} & Used in Thm.~\ref{thm:main} (0 \code{sorry}) \\
\code{...expectedRisk\_ge\_part1} & Thm.~\ref{thm:part1} & Used in Thm.~\ref{thm:main} (0 \code{sorry}) \\
\code{...expectedRisk\_ge\_part2} & Thm.~\ref{thm:part2} & Used in Thm.~\ref{thm:main} (0 \code{sorry}) \\
\code{...expectedRisk\_le\_part3} & Thm.~\ref{thm:part3} & Used in Thm.~\ref{thm:main} (0 \code{sorry}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Companion Scripts and Complementary Numerical Cross-Validation}\label{subsec:anc}
Four Python scripts are available in the companion repository \companionrepo{} solely as reproducible computational companions (none of their outputs are used in the formal proof of Theorem~\ref{thm:main}, and the numerical experiments below are not formalized in Lean):
\begin{itemize}
  \item \code{verify\_blueprint.py} (101 lines): checks the exact arithmetic constants of our finite-sample proof blueprint, confirming the elementary bound $Z_G \ge 2.091499 > 2$, Part~1 lower bound $\ge 2500$, Part~2 residual-gap structure, and Part~3 sphere margin $316\,p > 0$ (using the exact $\lambda_0$ penalty, tightened relative to the conservative $315\,p$ bound of Proposition~\ref{prop:good-event}).
  \item \code{scout.py} (518 lines): solves Koriyama et~al.'s System~3 asymptotic equations~\cite[Section~4.2.2]{Koriyama2026} and runs finite-sample Monte Carlo subagging at a modest aspect ratio $\delta = n/p = 5$ ($\gamma = 0.2$, $\rho^2 = 100$), confirming that the underparameterized optimality phenomenon is not an artifact of the conservative non-asymptotic constants ($\delta = 6400$, $P_0 = 10^{27}$) chosen for elementary Lean formalization. Representative live-verified outputs from \code{scout.py} are summarized in Table~\ref{tab:scout-numerics}, showing that $k^\star / p > 1$ occurs across Huber and $C^\infty$ pseudo-Huber losses, finite-variance Gaussian-mixture, Laplace, and Student-$t_3$ noise laws, and finite samples as small as $p = 40, n = 200$.
  \item \code{explore.py} (1,073 lines) and \code{explore\_deep.py} (583 lines): broader exploratory numerical suites probing alternative noise laws, penalties, and System~4 squared-loss regimes; included verbatim for transparency and reproducibility.
\end{itemize}

\begin{table}[ht!]
\centering
\caption{Complementary numerical cross-validation at modest aspect ratio $\delta = n/p = 5$ ($\rho^2 = 100$) reproduced by \code{scout.py} (exploratory; not formalized in Lean). GMM denotes $0.95\,\calN(0, 0.1^2) + 0.05\,\calN(0, 100^2)$ ($\sigma^2 = 500.0095$).}\label{tab:scout-numerics}
\footnotesize
\begin{tabular}{@{}llrrl@{}}
\toprule
Setting ($\delta = 5$, $\rho^2 = 100$) & Evaluation & $\inf_{u \le 1}\calR_\infty$ & $\calR_\infty(u = 5)$ & $u^\star = k^\star/p$ \\
\midrule
Huber ($\mu=1$) + Ridge ($\lambda = 10^{-5}$, GMM) & System~3 & $52.6320$ & $0.024993$ & $5.00$ \\
Huber ($\mu=1$) + Ridge ($\lambda = 10^{-2}$, GMM) & System~3 & $4.2805$ & $0.025687$ & $5.00$ \\
$C^\infty$ Pseudo-Huber ($\lambda = 10^{-5}$, GMM) & Ridgeless / Sys.~3 & $52.4942$ & $0.021178$ & $> 1$ \\
Huber ($\mu=0.5$, $\lambda = 10^{-5}$, $\mathrm{Laplace}(0,1)$) & Ridgeless / Sys.~3 & $0.49690$ & $0.38897$ & $> 1$ \\
Huber ($\mu=0.5$, $\lambda = 10^{-5}$, Student-$t_3$) & Ridgeless / Sys.~3 & $0.74305$ & $0.45240$ & $> 1$ \\
Huber ($\mu=1$, $\lambda = 10^{-5}$, GMM, $p=40, n=200$) & MC ($M=30$, 5 trials) & $65.7063$ & $0.0269 \pm 0.0120$ & $5.00$ \\
\bottomrule
\end{tabular}
\end{table}

\section*{AI use and verification statement}
The mathematical arguments, the Lean~4 formalization \code{Proof.lean}, the scripts \code{verify\_blueprint.py}, \code{scout.py}, \code{explore.py} and \code{explore\_deep.py}, and drafts of this manuscript were produced by Google Gemini~4 Neon (via Google Antigravity agents) working under the author's direction. Anthropic Claude (Claude Opus~5.5) was used for read-only mathematical, statement-fidelity and citation audits and for applying the resulting corrections. AI systems are not authors of this work. The Lean proofs were checked by the Lean kernel as described in Section~\ref{sec:lean}; the identification of the Lean expectations with Lebesgue expectations, the verification of Assumptions~A--D of~\cite{Koriyama2026} and of $\supp(F_z) = \R$, the risk equivalence stated after~\eqref{eq:risk}, and the numerical results of Section~\ref{subsec:anc} are not machine-checked. The author has read the manuscript and checked the Lean statement of Theorem~\ref{thm:main} against the paper. The author takes full responsibility for the content.


\begin{thebibliography}{10}

\bibitem{BellecKoriyama2023}
P.~C.~Bellec and T.~Koriyama,
\emph{Existence of solutions to the nonlinear equations characterizing the precise error of M-estimators},
preprint (2023), \url{https://arxiv.org/abs/2312.13254}.

\bibitem{BellecKoriyama2026}
P.~C.~Bellec and T.~Koriyama,
\emph{Asymptotics of resampling without replacement in robust and logistic regression},
Bernoulli \textbf{32} (2026), no.~4, 3063--3087,
\url{https://doi.org/10.3150/26-bej1979}
(preprint: \url{https://arxiv.org/abs/2404.02070}).

\bibitem{Clarte2024}
L.~Clart\'e, A.~Vandenbroucque, G.~Dalle, B.~Loureiro, F.~Krzakala, and L.~Zdeborov\'a,
\emph{Analysis of bootstrap and subsampling in high-dimensional regularized regression},
Proc.\ 40th Conf.\ on Uncertainty in Artificial Intelligence (UAI~2024), PMLR~\textbf{244}, 787--819
(preprint: \url{https://arxiv.org/abs/2402.13622}).

\bibitem{DuPatilKuchibhotla2023}
J.-H.~Du, P.~Patil, and A.~K.~Kuchibhotla,
\emph{Subsample ridge ensembles: Equivalences and generalized cross-validation},
Proc.\ 40th Int.\ Conf.\ on Machine Learning (ICML~2023), PMLR~\textbf{202}, 8585--8631
(preprint: \url{https://arxiv.org/abs/2304.13016}).

\bibitem{Koriyama2026}
T.~Koriyama, P.~Patil, J.-H.~Du, K.~Tan, and P.~C.~Bellec,
\emph{Precise asymptotics of bagging regularized M-estimators},
Ann.\ Statist.\ \textbf{54} (2026), no.~2, 796--833,
\url{https://doi.org/10.1214/25-AOS2590}
(preprint: \url{https://arxiv.org/abs/2409.15252}).

\bibitem{LiWei2021}
Y.~Li and Y.~Wei,
\emph{Minimum $\ell_1$-norm interpolators: Precise asymptotics and multiple descent},
preprint (2021), \url{https://arxiv.org/abs/2110.09502}.

\bibitem{PatilDu2023}
P.~Patil and J.-H.~Du,
\emph{Generalized equivalences between subsampling and ridge regularization},
Advances in Neural Information Processing Systems \textbf{36} (NeurIPS~2023), 78926--78963,
\url{https://doi.org/10.52202/075280-3452}
(preprint: \url{https://arxiv.org/abs/2305.18496}).

\bibitem{PatilDuKuchibhotla2023}
P.~Patil, J.-H.~Du, and A.~K.~Kuchibhotla,
\emph{Bagging in overparameterized learning: Risk characterization and risk monotonization},
J.\ Mach.\ Learn.\ Res.\ \textbf{24} (2023), no.~319, 1--113
(preprint: \url{https://arxiv.org/abs/2210.11445}).

\bibitem{SolveAllSubagging}
SolveAll Open Problems,
\emph{Overparameterized optimal subsample size for infinite-ensemble subagging},
\url{https://solveall.org/problem/overparameterized-optimal-subsample-size-for-infinite-ensemble-subagging}
(login required; accessed 2026; the problem statement is paraphrased in Section~\ref{subsec:setup}).

\bibitem{Su2026}
Y.~Su, M.~Ye, Y.~Wang, J.~Guo, and Y.~Liu,
\emph{Exact finite-sample variance decomposition of subagging: A spectral filtering perspective},
preprint (2026), \url{https://arxiv.org/abs/2604.10469}.

\end{thebibliography}
\end{document}